\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{array,booktabs,xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{173B5D}
\definecolor{action}{HTML}{00685F}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=action,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Zero Curvature of a Local Response Table Selects Complex Quantum State Spaces},pdfsubject={Operational reconstruction, Jordan cones and the dimension of composite systems},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Herm}{\operatorname{Herm}}

\title{\vspace{-1.6em}\bfseries Zero Curvature of a Local Response Table\\[.17em] Selects Complex Quantum State Spaces}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small Correspondence\enspace\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.2em}
\begin{abstract}
Can local probabilities determine the scalar field of quantum theory before
one knows whether local measurements determine joint states? We study a
continuous reversible motion on an isolated pair in a finite-dimensional
causal operational theory. Its marginal velocities act jointly irreducibly
on local state differences and vary with a setting. For a square table of
product preparations and product outcomes the log absolute determinant
has zero first derivative and nonpositive second derivative at time zero.
Zero curvature forces a complex density-matrix space on the elementary
system and a Hamiltonian commutator in product coordinates up to a
transpose convention. A sharp comparison with squared differences of
marginal velocities can select the same local cone even at negative
curvature. At zero curvature, continuity of the contact semigroup with
one spectator makes transfer from product inputs to invisible directions
either zero or injective. If this transfer is nonzero, the pair dimension
is at least three times the product dimension. If transfer occurs in
both directions, the factor rises to four. Both bounds are attained. We give separate
preparation and readout criteria for recovering quantum composites and
distinguish instruments in operational closure from exact implementations.
\end{abstract}

\section{What can one infer from a short interaction?}\label{sec:intro}

Prepare two systems independently, let them interact for time $t$, and measure each
system separately. Repeat with different local preparations and outcomes. A square
array of the resulting probabilities measures the volume of a family of signals
in local coordinates. Even if the underlying motion is reversible, the volume of
these signals can change. A distinction lost to the local measurements may still
be present in the joint system.

This paper asks what happens when there is no loss to second order.
The quantity we call \emph{curvature} is the second time derivative of a log
determinant at the start of the experiment. Its sign and equality case are
independent of the choice of probability coordinates. The key hypothesis on
the interaction is visible already in its first derivatives. Changing one input
changes the velocity of a difference on the other input, and the family of
marginal velocities leaves no proper nonzero space of differences invariant.

The argument has two stages. First, conditioning the contact on a local outcome
gives infinitesimal transformations of the local cone. The marginal hypothesis
makes these transformations rich enough to imply homogeneity and self-duality.
The possible cones then form a short list. On a noncomplex cone the infinitesimal
rotations and the traceless observables transform differently. Positivity assigns
a strictly positive cost in lost volume to their coupling. On a complex matrix
cone the two representations coincide, and cancellation is possible. The
equality case determines how their coefficients fit together in a commutator.

Second, a commutator in product coordinates gives only a part of the actual
generator. To control the missing part we allow one additional, untouched
system. Continuous placement of the contact on this larger register lets us
lift local filters to the pair. Rank-one filters constrain every direction
invisible to product measurements. They give a sharp dimension gap and explain
why the behaviour of an independently initialized pair matters for composition.

\paragraph{What is known about the measurements.}
The volume of states accessible under a quantum channel can be studied
through its determinant \cite{volume}. Veitia et al.\ \cite[Eq.~(13)]{ratio}
express the absolute determinant as a ratio of determinants of probability
tables. Log determinants also occur in tests of context independence
\cite{logdet}. We use this established statistic for the compression of
a potentially larger reversible motion. The compression need not preserve
the usual quantum tensor cone or form a semigroup. The issue is what
positivity of the full experiment implies about its second derivative.

\paragraph{Reconstructing the elementary system.}
Masanes et al.\ \cite{ball} and Krumm and M\"uller \cite{balls} investigate
interacting systems with ball state spaces. De la Torre et al.\
\cite[Eqs.~(9)--(12)]{localstructure} use second-order positivity
constraints on product probabilities with quantum local structure.
For our product table, the second derivative can differ from the square
of the visible generator by a term that factors through invisible
directions. We keep this term throughout. The single-wire cone itself
must also be determined. Barnum and Wilce \cite{bw} study locally
tomographic Jordan composites with a qubit. Barnum, Ududec and
van de Wetering \cite{barnum2023} derive Jordan structure from homogeneity
and pure-state transitivity. Barnum, M\"uller and Ududec
\cite[Theorem~31]{energy} use energy observability to select complex
quantum theory. Here local tomography, pure-state transitivity and
an observable assigned to each generator are all absent from the
hypotheses of the field test.

The continuous limit of repeated weak contacts has a direct precedent
in the collision reconstruction of Giannelli and Chiribella
\cite{collision}. Their dynamical principle uses universality and
stationarity on identical inputs. We use a single contact with
irreducible marginal responses that vary with a setting. No ability
to simulate all local motions by selecting the setting is assumed.
The additional data are the short-time probabilities of the pair.

\paragraph{Reconstructing composites.}
Barnum, Graydon and Wilce \cite{jcomp,shadow} exhibit extra classical
information in composites of complex systems and characterize maps
that descend to local statistics. Erba and Perinotti \cite{latent}
introduce one latent Hilbert factor per unordered pair, with a fixed
state inserted by independent composition. We use that state-space
construction explicitly in Proposition~\ref{prop:edge}. The question
here is how many extra coordinates are needed for a specified direction
of infinitesimal transfer, and whether the same restricted devices can
both prepare and read them.

A reversible-orbit criterion \cite{orbit} concerns coverage of pure
products on a square under local equivalence. Here no orbit coverage
is assumed. The replay test \cite{clock} probes iterated joint dynamics.
The rank-four criterion \cite{ranktest} constrains the marginals
of pure preparations. Our field test uses product inputs and product
outputs at a single delay per trial. Neither a purifying system nor
the return of an incoming setting is needed. Returned settings enter
a separate criterion for exact implementation.

\section{The experiment and the main results}\label{sec:requirements}

\subsection{Operational setting}
We use a finite-dimensional causal operational framework, with conventions
as in \cite[Appendix A]{nak}. Each type $X$, including every composite, has a
proper cone $C_X$ in its real span $V_X$, a unique deterministic effect $u_X$,
and a compact convex base
$\Omega_X=\{x\in C_X:u_Xx=1\}$. All its points are available preparations.
Pure states are extreme points. An instrument has finitely many branches
(events), acting linearly and positively on states. The normalization of the
output is the branch probability. The sum is a channel, meaning a deterministic
operation. Effects are events with trivial output. Physical effects separate
states, and an outcome can be grouped with its complement into a binary test.
Some type has two states perfectly distinguished by an actual binary test.

We allow the trivial type, finite sequential and parallel composition, discards,
conditioning, coarse-graining and finite classical randomization with arbitrary
probabilities. Conditioning is classical control on a recorded outcome.
Branches retain their probabilities throughout. No deterministic channel
is obtained merely by renormalizing a successful branch.
Regrouping and permuting systems are natural reversible
identifications. Parallel composition is bilinear on events, obeys interchange
with sequential composition, and factors probabilities on independent
experiments. In particular $u_{XY}=u_X\otimes u_Y$. Events are identified by
their action with all untouched reference systems. Their actions on isolated
inputs alone need not suffice for identification. All limits of instruments
refer to fixed types and outcome labels with the deterministic sum constraint
retained. Operational convergence means convergence of the branch actions on
each fixed extension. After local tomography this is ordinary finite-dimensional
map convergence. An \emph{actual} instrument has a finite implementation of
all its branches together.

Fix an elementary type $A$ with $\dim V_A>1$. For conclusions on all types
assume that each type is a tensor factor of some $A^m$, up to reversible
identification. We use the term \emph{wire} for a copy of $A$. Write
\[
 V=V_A,\quad W=\ker u,\quad u=u_A,\quad n=\dim_{\R}V,\quad
 \omega=\text{centroid of }\Omega_A .
\]
The centroid uses affine volume, is interior, and is fixed by every base
automorphism. A \emph{blank} on two wires is the independent preparation
$\theta=i(\omega\otimes\omega)$ defined below. Interiority of this pair
in $C_{AA}$ is a separate condition.

\subsection{Product coordinates and two derivatives}
Independent preparations and the joint probabilities of local outcomes give
linear maps
\[
 V\otimes_{\R} V \ \xrightarrow{\ \ i\ \ }\ V_{AA}
             \ \xrightarrow{\ \ \pi\ \ }\ V\otimes_{\R} V,\qquad
                 \pi i=I .
\]
Indeed, $i$ sends simple tensors to independent preparations and
$(f\otimes g)\pi z$ is the probability for the local outcomes $f,g$ on $z$.
These operations respect isolated linear relations. Appending a fixed
independent state to a joint test gives a local effect on the other input.
Conditioning a joint state on one local effect gives a substate on the
other system. Testing it with a spanning family of outcomes therefore
determines the contraction using only the original effect row.
Bilinearity and separation extend the pairings to all rows. Factorization
on products gives the identity. Thus $V_{AA}=P\oplus K$, where
$P=\operatorname{im}i$ and $K=\ker\pi$. We sometimes suppress $i$ on inputs
and $\pi$ before a product row or a marginal. Local tomography for two types
means injectivity of their product readout. For a theory it means this
property for every pair of types.

A \emph{contact} is a family of actual two-wire channels $T_t$, $t\ge0$.
On the isolated pair assume $T_0=I$, $T_{s+t}=T_sT_t$, continuity and
$T_t\Omega_{AA}=\Omega_{AA}$. Thus $T_t=e^{tL}$ there. Physical availability
of inverse instructions is unnecessary. All measured derivatives at zero are right
derivatives. With $A_0=\pi Li$ put
\begin{equation}\label{eq:blocks}
  L=\begin{pmatrix} A_0 & B\\ C & L_K\end{pmatrix},\qquad
  B=\pi L|_K,\quad C=(I-i\pi)Li,\quad L_K=(I-i\pi)L|_K ,
\end{equation}
using $i$ to identify the first summand. The letter $C$ without a subscript
denotes a linear map.

For $p\in\Omega_A$ define the two slopes on $V$ by
\begin{equation}\label{eq:slopes}
 D_p x=(\id\otimes u)A_0(x\otimes p),\qquad
 E_p x=(u\otimes\id)A_0(p\otimes x).
\end{equation}
Their ranges are in $W$. The \emph{slope hypotheses} are joint real
irreducibility of all $D_p,E_p$ on $W$, and $D_p|_W\ne D_{p'}|_W$ for some
$p,p'$, after exchanging ports if needed. Irreducibility means there is no
common proper nonzero invariant real subspace. A basis of normalized settings
suffices for these linear tests.

Choose a basis of normalized preparations and a basis of physical outcome
rows on each wire. Pairwise products give $n^2$ columns and $n^2$ rows.
Let $C_t$ be the square array of probabilities with entry
$(f\otimes g)\pi T_t i(p\otimes q)$ for row $(f,g)$ and column $(p,q)$.
The outcomes in different rows may belong to different experiments. Since
$C_0$ is invertible, near zero we may form
\begin{equation}\label{eq:det}
 \ell(t)=\log\left|\frac{\det C_t}{\det C_0}\right|
        =\log|\det(\pi T_t i)|.
\end{equation}
The input and output basis determinants cancel. In particular $R_t=\pi T_t i$
need not form a semigroup. Expansion of the exponential gives
\[
 R_t=I+tA_0+\tfrac12t^2(A_0^2+BC)+O(t^3).
\]
The trace of its logarithm yields
\begin{equation}\label{eq:curvature}
 \boxed{\ \ell'(0)=\Tr A_0,\qquad
       \ell''(0)=\Tr(\pi L^2i-A_0^2)=\Tr(BC).\ }
\end{equation}
The splitting in \eqref{eq:blocks} need not be orthogonal in a
contact-invariant metric. In particular $B=-C^*$ is unavailable in general.
The sign in the following theorem requires a positivity argument.
In probability coordinates the test for nonnegative curvature reads
\[
 \lim_{t\downarrow0}\frac{1}{t^2}
    \log\left|\frac{\det C_{2t}\det C_0}{(\det C_t)^2}\right|\ge0 .
\]
A finite uncertainty interval containing zero cannot establish this exact
limiting inequality. Replacing $T_t$ by $T_{\alpha t}$, $\alpha>0$,
multiplies $\ell''(0)$ by $\alpha^2$ without changing the slope
hypotheses. Thus even a strictly negative value can be arbitrarily
close to zero if the time scale is unconstrained.
Corollary~\ref{cor:sharp} gives a comparison with marginal slopes that
removes this scale ambiguity for the local field test.

\subsection{Local structure and two routes to composition}

For the statements about transfer we impose a \emph{three-wire condition}.
The placed channels $T_t\otimes\id_A$ start at the identity on the whole
space $V_{AAA}$, obey the semigroup law there and are continuous there.
No surjectivity is required on three wires. Permutation gives any placement.
The isolated conditions by themselves specify only the actions on $V_{AA}$.

Two operational assumptions address different aspects of the passage to
many wires. The theorem below also allows their joint use.

\paragraph{Preparation spanning.}
For an unbounded set of output widths $m$, the states obtainable from
independent one-wire preparations by contacts, permutations and discards
span $V_{A^m}$ linearly. Extra independently prepared wires and classical
mixtures are allowed. Only the linear span matters.

\paragraph{Readout separation.}
At each width, every two distinct states can be distinguished with nonzero
bias by some finite circuit of contacts, permutations, operations with at most
one input and one output wire, fresh independent one-wire states, discarding
and classical control, with local final readings. The circuit can depend on
the two states. Contacts before the readings are allowed, so the circuit
can in principle transfer hidden information to a local record.

Write $\Sigma$ for interchange of the two product factors. An additional
condition for exact implementation is
\begin{equation}\label{eq:control}
 \text{$A_0$ and $\Sigma$ act jointly irreducibly over $\R$ on $\ker(u\otimes u)$.}
\end{equation}
By \emph{full quantum theory} we mean compatible complex density-matrix
bases with the usual tensor products and, for each finite outcome set, all
families of completely positive maps whose sum is trace preserving, with
their specified branch probabilities. The types need not realize every
Hilbert dimension. A purification on a copy of $X$ is a pure state on $XX$
with the prescribed first marginal.

\begin{theorem}[Curvature, hidden dimension and reconstruction]\label{thm:global}
Assume the isolated contact and the slope hypotheses of \eqref{eq:slopes}.
Then
\[
                         \ell'(0)=0,\qquad \ell''(0)\le0 .
\]
At equality the normalized one-wire base is affinely the density matrices
on $\C^d$ for some $d\ge2$. In the associated product coordinates $A_0$ is
a Hamiltonian commutator, possibly conjugated by transposition on one factor.

At equality assume also the three-wire condition. Either $C=0$ or $C$ is
injective on $V\otimes V$. In the latter case
\[
                      \dim V_{AA}\ \ge\ 3(\dim V_A)^2 ,
\]
and the factor three is sharp. If both $C\ne0$ and $B\ne0$, the sharp
factor is four. Still assuming equality and the three-wire condition,
each of the following three alternatives suffices for local tomography,
compatible complex matrix coordinates on
all types, exact purifications on copies and all finite quantum instruments
in operational closure.
\begin{enumerate}
\item Preparation spanning holds, and either $T_t\theta=\theta$ for all $t$
or $\dim V_{AA}<3(\dim V_A)^2$.
\item Readout separation holds and $\theta\in\operatorname{int}C_{AA}$.
\item Preparation spanning and readout separation hold, and $\dim V_{AA}<4(\dim V_A)^2$.
\end{enumerate}
With \eqref{eq:control} the instruments are actual. Conversely, for each
fixed nontrivial generating wire in full quantum theory, some contact
satisfies all three sets of assumptions, the isolated and three-wire
hypotheses, the slope hypotheses, equality and \eqref{eq:control}.
Without the control condition, even the three sets together need not
give all instruments exactly.
\end{theorem}

\subsection{When two settings are returned}
A return has two meanings before local tomography. Let $\eta,\zeta\in\Omega_A$
and let $D,E$ be linear maps on $V$. The \emph{visible} returns say that
for every $v\in V$
\begin{equation}\label{eq:visiblebias}
 A_0(v\otimes\eta)=Dv\otimes\eta,\qquad
 A_0(\zeta\otimes v)=\zeta\otimes Ev .
\end{equation}
The \emph{full} returns say that
\begin{equation}\label{eq:bias}
 Li(v\otimes\eta)=i(Dv\otimes\eta),\qquad
 Li(\zeta\otimes v)=i(\zeta\otimes Ev) .
\end{equation}
Exponentiation of a full return preserves the corresponding independent
setting at every time. We require that $D,E$ act jointly irreducibly on $W$
and that for some $x\in W$
\begin{equation}\label{eq:feed}
   (D_\eta-D_\omega)x
    =(\id\otimes u)A_0\big(x\otimes(\eta-\omega)\big)\ne0 .
\end{equation}

\begin{theorem}[Reconstruction with returned settings]\label{thm:field}
Suppose the isolated contact has $\ell''(0)\ge0$ and satisfies the visible
returns, the stated irreducibility of $D,E$ and \eqref{eq:feed}.
Then the one-wire base is a complex density-matrix space.
Under the three-wire condition and the full returns the contact also
preserves the product span and $\ell(t)=0$ for every $t\ge0$.

For a fixed nontrivial $A$ whose powers contain every type as a factor,
full quantum theory with all instruments actual is equivalent to the
existence of a contact satisfying the isolated and three-wire conditions,
$\ell''(0)\ge0$, preparation spanning, and full returns for two settings
with jointly irreducible $D,E$ on $W$ and \eqref{eq:feed}.
The same contact must meet all these requirements. It need not meet
\eqref{eq:control}.
\end{theorem}

Sections~\ref{sec:cartan}--\ref{sec:higher} prove the local assertions
and construct the lifted transformations. Sections~\ref{sec:cycle}
and~\ref{sec:copies} establish the transfer results.
Section~\ref{sec:complete} completes both proofs, including the converses.
Section~\ref{sec:examples} tests the assumptions by explicit models.

\section{From marginal slopes to a simple Jordan cone}\label{sec:cartan}

Throughout this section we assume the isolated contact and the slope
hypotheses in \eqref{eq:slopes}. We work with the linear actions of
events on isolated systems. Convergence of these actions does not imply
convergence to a specified action on a larger system.

\begin{lemma}[Local motions from repeated contacts]\label{lem:collision}
For every normalized setting $p$ and $s\in\R$, the transformations
$\exp(sD_p)$ and $\exp(sE_p)$ are base automorphisms in the closure of
the isolated actions of actual one-wire channels. The closed group $H$ they generate is
compact and connected, fixes $\omega$ and acts irreducibly on $W$,
with no nonzero fixed vector there.
\end{lemma}
\begin{proof}
The automorphisms of a compact spanning base form a compact group.
Indeed, the images of a basis of normalized states bound the maps and
their inverses, and limits of inverse pairs are inverse pairs.
Surjectivity of the contact on the isolated base implies invertibility
on its linear span. For any $t>0$, positive powers of $T_t$ return
arbitrarily close to the identity by compactness. Thus $T_{-t}=T_t^{-1}$
is in the closure of the positive-time contacts on this pair.

Supply $p$, apply $T_{s/N}$ and discard the second wire. On the first
wire the resulting map is $I+sD_p/N+O(N^{-2})$. For $s<0$ take the
isolated limit just described at fixed $N$. The $N$-fold composition
with fresh settings converges to $\exp(sD_p)$. Both signs give limits of isolated channel actions,
and the limits are inverses. Exchanging ports gives the
other family. Each motion fixes the centroid. The group generated by
the one-parameter subgroups is connected, as is its closure.
Invariance under the flows is equivalent to invariance under the
slopes. If $\dim W=1$, every connected compact linear group on $W$
is trivial, contradicting the variation of the marginal slope.
Thus $\dim W>1$ and irreducibility excludes a fixed vector in $W$.
\end{proof}

\begin{lemma}[Slices and positive rows]\label{lem:effect}
Let $\mathcal Q_0$ be the closure of the nonnegative multiples of
actual one-wire events from $A$ to $A$, in their isolated action.
Let $G$ be the identity component of
\[
   \{g\in\mathrm{GL}(V):g,g^{-1}\in\mathcal Q_0\},
   \qquad \mathfrak g=\operatorname{Lie}(G).
\]
Every slice of $A_0$ by a vector and a row at either port belongs to
$\mathfrak g$. Moreover
\[
   A_0\in\mathfrak g\otimes\mathfrak g,\qquad
   uG=\operatorname{int}C_A^*,\qquad
   G\omega=\operatorname{int}C_A .
\]
The closed cone of rescaled physical outcomes on $A$ equals $C_A^*$.
In particular, products of local dual positives are nonnegative on
the physical pair cone.
\end{lemma}
\begin{proof}
Composition and continuity of inversion give a closed subgroup of
$\mathrm{GL}(V)$ in the definition of $G$. Its members preserve
$C_A$ in both directions. The group $G$ contains all positive scalings
and, by Lemma~\ref{lem:collision}, contains $H$.

For an interior normalized $p$ and a nonzero physical outcome $f$,
put $X_{f,p}v=(f\otimes I)A_0(p\otimes v)$. Contracting the contact
with $p$ at the input and $f$ at the output, then dividing by $f(p)>0$,
gives
\[
 I+tX_{f,p}/f(p)+O(t^2).
\]
For negative $t$ this map is a limit of rescaled events by recurrence
on the isolated pair. Taking powers with steps of size $1/N$ as above
puts $\exp(s X_{f,p})$ in $\mathcal Q_0$ for both signs of $s$, so
$X_{f,p}\in\mathfrak g$. The same argument applies at the other port.
Interior states span $V$ and physical outcomes span $V^*$. Bilinearity
therefore gives the assertions for arbitrary vectors and rows. In
$\operatorname{End}(V)\otimes\operatorname{End}(V)$ the two slice
conditions put $A_0$ in the intersection of
$\mathfrak g\otimes\operatorname{End}(V)$ and
$\operatorname{End}(V)\otimes\mathfrak g$, which is
$\mathfrak g\otimes\mathfrak g$.

Choose $x\in W$ and settings $p,p'$ with $(D_p-D_{p'})x\ne0$,
exchanging the ports if needed. For a row $f$ detecting this difference,
\[
   u X_{f,x}(p-p')=f\big((D_p-D_{p'})x\big)\ne0.
\]
The space $u\mathfrak g$ contains $u$ by scaling and is invariant under
right multiplication by $H$ since $u h=u$ and $h$ normalizes
$\mathfrak g$. Its image in $W^*$ is nonzero and hence all of $W^*$
by irreducibility. Thus $u\mathfrak g=V^*$, making $uG$ open in the
dual interior by the submersion theorem.

It is relatively closed there as well. If $ug_j$ tends to an interior
row, then eventually $c u\le ug_j\le c' u$ in dual order for some
$0<c<c'$. The upper bound controls the images of a normalized basis
by compactness of the base. Composing the lower bound with $g_j^{-1}$
gives $ug_j^{-1}\le c^{-1}u$, controlling the inverses. A subsequence
converges with inverse in the closed group $G$. Connectedness of the
dual interior proves the orbit assertion.

To see primal transitivity, use Lebesgue measure on $V^*$ and define
on $\operatorname{int}C_A$
\[
 F(x)=\log\int_{C_A^*}\exp(-a(x))\,da,\qquad b(x)=-dF_x .
\]
On a neighborhood of each interior point the integrand is bounded by
$\exp(-c\|a\|)$ for some $c>0$, allowing differentiation under the
integral. The row $b(x)$ is the mean of this full-dimensional
probability density after normalization, hence is in the dual interior.
The Hessian is its positive definite covariance form, so $b$ is
injective by strict monotonicity of the gradient along segments.
A change of variables gives $b(gx)=b(x)g^{-1}$. Given two interior
points, dual transitivity matches their rows, and injectivity matches
the points. In particular $G\omega$ fills the primal interior.

Each $ug$ is a limit of rescaled physical outcomes, by discarding the
output of the approximating event. Taking closures gives $C_A^*$.
These row limits also define positive contractions with any fixed
spectator. To see this, pair the conditional output with any physical
outcome on the spectator. By measuring the spectator first, the value
is the limiting row applied to a fixed substate of $A$. A spanning
family of spectator outcomes therefore determines a unique limit,
which is positive by closedness. This proves the product assertion
without assuming that arbitrary pairs of physical states are separated
by product rows.
\end{proof}

\begin{lemma}[From marginal slopes to a simple Jordan cone]\label{lem:cartan}
Under the isolated contact and the two slope conditions, $C_A$ is
the cone of squares of a simple Euclidean Jordan algebra. In suitable
coordinates the unit effect is the Jordan trace and $\omega$ is the
identity divided by the rank. Every element of the identity component
of the normalized cone automorphism group is a limit of positive
multiples of actual events on the isolated wire. On any fixed extension,
each such approximating sequence admits a convergent subsequence.
\end{lemma}
\begin{proof}
The two $H$-modules $\R\omega$ and $W$ are irreducible and inequivalent.
A proper nonzero $G$-invariant space would have to be one of them
by compactness of $H$. The open primal orbit excludes $\R\omega$,
and the open dual orbit excludes the invariant hyperplane $W=\ker u$.
Every real endomorphism commuting with $G$ preserves the fixed line
of $H$. Subtracting its scalar on that line gives a commuting
endomorphism with nonzero kernel, hence zero. The complexified
representation is irreducible as well. Otherwise a proper nonzero
invariant complex subspace and its conjugate would have zero
intersection and full sum by real irreducibility. Acting by
$\mathrm i$ and $-\mathrm i$ on the two summands would give a
commuting real complex structure. Connectedness gives irreducibility
also for the complexified Lie algebra.

\paragraph{An inner product preserved by the compact part.}
The solvable radical of $\mathfrak g_{\C}$ acts by scalars.
Indeed, triangularize the radical by Lie's theorem. Its diagonal
weights, counted with multiplicity, are invariant as a multiset
under conjugation by $G$, by the characteristic polynomials on
the radical. Each weight is fixed by connectedness. Thus the
bracket of the whole algebra with the radical is an ideal acting
by strictly upper triangular matrices. Its common kernel is nonzero
and invariant under the whole algebra, so the ideal vanishes.
Schur's lemma now gives the scalar assertion. Since scalings belong to
$G$, $\mathfrak g$ is a real semisimple algebra plus $\R I$.

Use the Cartan decomposition of the semisimple part, with compact
part containing $\operatorname{Lie}(H)$. Indeed the scalar component
of a compact infinitesimal motion vanishes by trace, and in the adjoint
group the compact image of $H$ is conjugate into the compact
subgroup of a Cartan decomposition \cite[Theorem~44.15]{etingof}.
Conjugate that decomposition back.
For a decomposition $\mathfrak k_c\oplus\mathfrak p_c$ so chosen,
$\mathfrak k_c+\mathrm i\mathfrak p_c$ is a compact real form.
Average a Hermitian metric on the complexification over the simply
connected compact group of this form and restrict its real part to
$V$ \cite{knapp,fulton}. Then $\mathfrak k_c$ acts by skew-adjoint
operators and $\mathfrak p_c$ by self-adjoint ones. Hence
$\mathfrak g$ is stable under adjoint, and so is the connected group
$G$ by exponentiation. The vector representing $u$ in this metric
is fixed by $H$, so is a positive multiple of $\omega$. Under metric
duality the orbit $uG$ therefore corresponds to $G\omega$, since
$G$ contains the scalings. Taking closures in Lemma~\ref{lem:effect}
proves self-duality.

\paragraph{The Jordan identity element and its rotations.}
We use the symmetric cone theorem and the structure of Euclidean
Jordan algebras \cite[Chapters I and III--V]{faraut}. To fix the identity,
let the full orthogonal stabilizer of the cone act on $\omega$.
It is compact and contains $H$. The average is interior and fixed
by $H$, hence a positive multiple of $\omega$. Thus this whole
orthogonal group fixes $\omega$. In the symmetric cone construction
we may take $\omega$ as the identity, with the chosen inner product
associative. In the full cone Lie algebra the self-adjoint generators
are the multiplication operators $J_s:x\mapsto s\circ x$ and the
skew-adjoint generators are derivations.

Evaluation at $\omega$ maps the self-adjoint part of $\mathfrak g$
onto $V$, since $G\omega$ is open and the skew part annihilates
$\omega$. On all Jordan multiplications evaluation at the identity
is injective. Thus $\mathfrak g$ contains every multiplication.
Their brackets span the derivations. Indeed, for a derivation $D$
orthogonal to all such brackets in the Frobenius metric,
\[
 0=\Tr(D[J_s,J_t])=\Tr([D,J_s]J_t)=\Tr(J_{Ds}J_t).
\]
Taking $t=Ds$ shows $J_{Ds}=0$ by self-adjointness, so $Ds=0$
for every $s$. Thus $G$ contains the connected Jordan automorphism group. The algebra is simple. Otherwise the
connected group $H$ of orthogonal cone automorphisms would fix the
identity of each simple summand, contradicting its one-dimensional
fixed space. On a simple algebra the associative metric is proportional
to the trace metric. If $e$ is the identity and $r$ the rank, the
functional $u$ is consequently $\operatorname{tr}_J/r$ in these
coordinates, since $u(\omega)=1$. Rescaling the state coordinates
by $1/r$ gives $u=\operatorname{tr}_J$ and $\omega=e/r$.
The normalized cone automorphisms are precisely Jordan automorphisms.
Indeed they fix the centroid and thus $e$, whose stabilizer in the
cone group is the Jordan automorphism group, and conversely these
automorphisms preserve the trace.

Finally each connected normalized rotation belongs to $G$ and thus
has the stated approximants. For a rescaled event with isolated map
$g_j$ and any normalized input $z$ with spectator, the output mass
is $u g_j z_A$ by discarding the spectator first. Convergence on the
wire bounds these masses on a basis of joint states. Positivity and
compactness of the joint base bound the matrices of the extended maps.
A subsequential limit is positive and preserves mass when the limiting
isolated action is normalized. We need no inverse for this limit.
\end{proof}

\section{Strict curvature loss outside the complex case}\label{sec:real}

Use the Jordan coordinates of Lemma~\ref{lem:cartan}, with trace
inner product $\langle x,y\rangle=\operatorname{tr}_J(x\circ y)$.
Write $K_0$ for the connected Jordan automorphism group and
$\mathfrak k$ for its Lie algebra of derivations. Set
$J_M=\{J_s:s\in M\}$ for a subspace $M\subseteq V$. We use $\Tr$ for
ordinary operator traces and $\|\cdot\|_F$ for operator Frobenius norms.
Here $W=e^\perp$ and the cone Lie algebra is
$\mathfrak k\oplus J_V$. We have $uH=0$ for $H\in\mathfrak k$,
whereas $uJ_s=\langle s,\cdot\rangle$. Consequently the slice
condition of Lemma~\ref{lem:effect} and $(u\otimes u)A_0=0$ remove
the entire $J_V\otimes J_V$ component of $A_0$. This leaves
\begin{equation}\label{eq:jordanspaces}
 \begin{split}
  &(\mathfrak k\otimes\R I)\oplus(\R I\otimes\mathfrak k)
         \oplus(\mathfrak k\otimes\mathfrak k)\\
  &\hspace{15mm}{}\oplus(\mathfrak k\otimes J_W)
         \oplus(J_W\otimes\mathfrak k).
 \end{split}
\end{equation}
In particular $\ell'(0)=\Tr A_0=0$ since every derivation is skew.
A change of marginal slope requires a nonzero component in one of
the last two spaces. The first two terms give setting-independent
local motions and the third vanishes under either marginal.

\begin{theorem}[Strict loss for noncomplex cones]\label{thm:real}
Assume the hypotheses of Lemma~\ref{lem:cartan}. If the simple
Jordan algebra is not isomorphic to a complex Hermitian matrix
algebra, then $\ell''(0)<0$.
\end{theorem}

\begin{proof}
We first distinguish the representations on the last two spaces
of \eqref{eq:jordanspaces}. A second-derivative estimate will
then be needed only for a single tensor in each of them. We pass
from those estimates to the physical generator by a compact group
action, allowing for the kernel $K$ of the product readout.

\paragraph{The local representations.}
Use a Jordan frame $p_1,\ldots,p_r$, a decomposition of the identity
into pairwise orthogonal primitive idempotents. Its off-diagonal Peirce
spaces $V_{ij}$ have common dimension $d$. In this section only,
$d$ denotes this Peirce dimension. They consist of vectors
on which $J_{p_i}$ and $J_{p_j}$ have eigenvalue $1/2$ and the other
frame multiplications vanish. Write
\[
 n=\dim V=r+d r(r-1)/2,\qquad \beta=dr/2,\qquad T=n+\beta .
\]
Here $r\ge2$, since the wire is nontrivial. We use the spectral theorem,
Peirce rules, transitivity on frames and classification of simple
Euclidean Jordan algebras \cite[Chapters III--V]{faraut}. In particular
$d=2$ gives the complex matrix algebras, including the three-dimensional
ball at rank two. Assume $d\ne2$.

Except for $r=2,d=1$, the action of $K_0$ on $W$ is absolutely
irreducible. To check this, first consider the pointwise frame
stabilizer in $K_0$. For $v,w\in V_{ij}$ the derivation
$[J_v,J_w]$ kills the frame and acts on $V_{ij}$ by
\[
 z\longmapsto \big(\langle w,z\rangle v-\langle v,z\rangle w\big)/2 ,
\]
since $v\circ w=\langle v,w\rangle(p_i+p_j)/2$ there.
As the stabilizer preserves each $V_{ij}$, these rotations leave
no fixed off-diagonal component when $d\ge2$. For $d=1$, $r\ge3$,
use the real symmetric matrix realization. For every pair $i,j$
some determinant-one diagonal sign matrix flips that pair space
and fixes the frame.

Thus an endomorphism of $W$ commuting with $K_0$ preserves the
traceless diagonal space. Frame permutations act there by the
standard permutation representation on the sum-zero hyperplane,
whose commutant is scalar. Indeed a commuting matrix extended by
zero on the constant line has constant diagonal and constant
off-diagonal. Every vector can be diagonalized in a frame and all
ordered frames are conjugate under $K_0$. The endomorphism is
therefore scalar on $W$, proving absolute irreducibility by
complexification and compactness. The action of $\mathfrak k$ on
$W$ is faithful because derivations kill $e$. Its center acts by
skew scalars, hence is zero. Its adjoint representation is the sum
of the absolutely irreducible adjoint modules of its compact simple
ideals.

None of these ideals is equivalent to $W$. Otherwise the other
ideals would act trivially on $W$ and faithfulness would give
$\dim\mathfrak k=n-1$. The infinitesimal orbit of the frame has
dimension $n-r$. Indeed, differentiating $p_i\circ p_i=p_i$ places
its variation in the Peirce $1/2$-space, and the two variations on
each $V_{ij}$ are opposite since the sum of the frame is fixed.
Each is attained independently since $[J_v,J_{p_i}]$ sends $p_i$
to $v/4$, $p_j$ to $-v/4$ and the other frame members to zero.
For $d=1$ the infinitesimal stabilizer vanishes, since it is skew
on each one-dimensional pair space. Thus $\dim\mathfrak k=n-r<n-1$.
For $d\ge3$, the infinitesimal stabilizer has dimension at least
$\lfloor r/2\rfloor d(d-1)/2>r-1$. Use the rotations computed
above on disjoint pairs. Each such bracket vanishes on the other
selected pair spaces by the Peirce rules, so the dimensions add.
This gives $\dim\mathfrak k>n-1$.

For the remaining disk $r=2,d=1$, $K_0=\mathrm{SO}(2)$ rotates $W$
irreducibly over $\R$, while $\mathfrak k$ is a trivial line.
In all cases the invariant symmetric forms on $W$ are scalar
multiples of the metric.

\paragraph{A trace identity for product data.}
Let $R(t)$ be a twice differentiable path on $V\otimes V$ with
$R(0)=I$, preserving $u\otimes u$. Suppose that for both signs of
small $t$ it takes product states to vectors nonnegative against
all products of positive rows. Put $F=R''(0)$. For primitive
idempotents $p,q$, set $p_0=p$, $p_1=e-p$ and likewise for $q$, and
write
\[
 d_{ij}=\langle p_i\otimes q_j,F(p\otimes q)\rangle .
\]
The three entries with $(i,j)\ne(0,0)$ are nonnegative because
the corresponding functions start at a two-sided minimum of zero.
All four sum to zero by normalization.

Take $p,q$ independently with the invariant distribution. We have
$\mathbb E p=e/r$. The operator $\mathbb E\,pp^{\mathsf T}$ is
$1/r$ on $\R e$ and $(1-1/r)/(n-1)=1/T$ on $W$, by invariance and
$\|p\|=1$. Thus
$I=\mathbb E[(np-\beta(e-p))p^{\mathsf T}]$.
Tensoring the two identities and eliminating $d_{00}$ gives
\begin{equation}\label{eq:ejatrace}
 -\Tr F=nT\,\mathbb E(d_{10}+d_{01})
              +(n-\beta)T\,\mathbb E d_{11}\ \ge 0 .
\end{equation}
Indeed $n-\beta=r+dr(r-2)/2>0$.

\paragraph{The cost of one tensor.}
Suppose $R'(0)=H\otimes J_s$ with $H\in\mathfrak k$ and $s\in W$.
We claim
\begin{equation}\label{eq:ejastrict}
  -\Tr\big(F-R'(0)^2\big)\ \ge\
     \frac{(n-\beta)\beta}{2T}\|H\|_F^2\|s\|^2 .
\end{equation}
Let $\Pi_p$ be orthogonal projection onto the Peirce $1/2$-space
of $p$. For any twice differentiable cone-valued path $z(t)$ with
$z(0)=\mu p$, $\mu>0$, valid on both sides of zero,
\begin{equation}\label{eq:peircecost}
 \langle e-p,z''(0)\rangle\ge \|\Pi_p z'(0)\|^2/\mu .
\end{equation}
To see this, complete $p$ to a frame. For another member $a$ and
a unit vector $v$ in their pair space, the Peirce rules give a
primitive idempotent
\[
 a(t)=\cos^2(ct)a+\sin^2(ct)p+\sqrt{2}\sin(ct)\cos(ct)v .
\]
Indeed it squares to itself and has trace one. The function
$\langle a(t),z(t)\rangle$ is nonnegative and zero at zero.
Its quadratic coefficient is
$\langle a,z''(0)\rangle/2+\sqrt{2}c\langle v,z'(0)\rangle+\mu c^2$.
Minimizing over $c\in\R$, maximizing the resulting bound over $v$
and summing over $a$ proves \eqref{eq:peircecost}.

Condition $R(t)(p\otimes q)$ on the second output row represented
by $q$. The result lies in the local cone by product positivity and
self-duality. Since $Hp$ lies in the Peirce $1/2$-space and
$J_s q=\langle s,q\rangle q+\Pi_q s/2$, we obtain
\[
 d_{10}\ge \langle s,q\rangle^2\|Hp\|^2 .
\]
Now take a complementary frame member $a$ for $q$ and test against
$q_\epsilon=\sin^2\epsilon\,q+\cos^2\epsilon\,a+
\sqrt{2}\sin\epsilon\cos\epsilon\,v$ for a unit vector $v$ in
their pair space. The conditional path starts at
$\sin^2\epsilon\,p$, with derivative
$\langle q_\epsilon,J_s q\rangle Hp$.
As $\epsilon\downarrow0$ the ratio
$\langle q_\epsilon,J_s q\rangle/\sin\epsilon$ tends to
$\langle v,s\rangle/\sqrt{2}$. Applying \eqref{eq:peircecost},
taking this limit, optimizing over $v$ and summing over $a$ gives
\[
 d_{11}\ge \|Hp\|^2\|\Pi_q s\|^2/2 .
\]
On $W$ the mean of $\Pi_q$ is $2\beta I/T$ since its rank is
$d(r-1)$. Also $\mathbb E\|Hp\|^2=\|H\|_F^2/T$. Using $d_{01}\ge0$
in \eqref{eq:ejatrace} gives
\[
 -\Tr F\ \ge\
       \frac{n+(n-\beta)\beta}{T}\|H\|_F^2\|s\|^2 .
\]
Diagonalize $s$ in a frame with eigenvalues $s_i$ summing to zero.
On the diagonal and pair spaces $J_s$ has eigenvalues $s_i$ and
$(s_i+s_j)/2$, the latter with multiplicity $d$. Thus
$\|J_s\|_F^2=(1+d(r-2)/4)\|s\|^2$. Since $H$ is skew,
$\Tr(R'(0)^2)=-\|H\|_F^2\|J_s\|_F^2$.
Subtraction gives \eqref{eq:ejastrict}. Exchanging the factors
gives the same bound for $J_s\otimes H$.

\paragraph{A compact action on part of the physical pair.}
Rotations on the isolated wire may have many limits on the pair.
To retain a group action, consider the semigroup of triples consisting
of two rescaled local events and their parallel action on the pair.
Take its simultaneous closure, then retain the triples whose two
local members belong to $K_0$. Denote the resulting semigroup by
$\mathcal S$. It projects onto $K_0\times K_0$ by
Lemma~\ref{lem:cartan}, using separately placed limits and
composition. For a triple $(g,h,M)$, the operational product rules
and passage to the limit give
\[
         Mi=i(g\otimes h),\qquad
         \pi M=(g\otimes h)\pi .
\]
For the second identity, pull back each product of local outcomes
before taking the limit. Thus $M$ preserves both $i(V\otimes V)$
and $K$ and is positive and normalization-preserving. These maps
are bounded on the compact spanning base, so $\mathcal S$ is compact.
The pair action determines $g,h$ by evaluation on products and
taking marginals. We henceforth identify $\mathcal S$ with its
pair actions.

Choose a member of minimum rank. A subsequence of its positive
powers converges to an idempotent $E\in\mathcal S$. Indeed bounded
powers exclude nontrivial Jordan blocks on the unit circle, the
eigenvalues there recur simultaneously to one along a subsequence,
and the other blocks decay. The limit has minimum rank. Its local
actions are idempotents in a group, so $Ei=i$ and $\pi E=\pi$.
Set $U=\operatorname{im}E$. Then
\[
        U=i(V\otimes V)\oplus(U\cap K),\qquad
        \widehat K=\{EM|_U:M\in\mathcal S\}.
\]
Each member of $\widehat K$ is invertible on $U$ since $EME$ has
rank at least $\dim U$. This compact semigroup is a group, since
the closure of the powers of each member contains its inverse by
recurrence in the compact set of invertibles. It maps onto
$K_0\times K_0$, because compression by $E$ leaves the action on
products unchanged.

The cone on $U$ is $U\cap C_{AA}=E C_{AA}$, with base the image
of the pair base under $E$. Its normalized automorphisms include
$\widehat K$. They also include $\exp(tL_U)$ for $L_U=EL|_U$ and
$t\in\R$. Indeed $(E T_{t/j}|_U)^j$ converges to this exponential,
and using the opposite sign of $t$ gives its inverse on $U$.
Consider the path on $U$
\[
 e^{-t L_U} E T_t|_U
   =I_U+\tfrac12 t^2 E L(I-E)L|_U+O(t^3).
\]
Its compression by $\pi$ and $i$ satisfies the hypotheses of
\eqref{eq:ejatrace} by Lemma~\ref{lem:effect}, and its compressed
second derivative is $B(I-E)C$. Thus
\[
       \Tr\big(B(I-E)C\big)\le0 .
\]
Here and in $BEC$, $E$ acts on $K$ by restriction. Since
$\ell''(0)=\Tr(BC)$, it remains to show $\Tr(BEC)<0$.

\paragraph{Combining all interaction terms.}
Let $\mathcal L$ be the real span of the $\widehat K$-conjugates
of $L_U$. Every $J\in\mathcal L$ belongs to the Lie algebra of
normalized cone automorphisms on $U$. Define
\[
 \mathcal A(J)=\pi J i,\qquad F_J=\pi J^2 i,\qquad
 Q(J)=-\Tr\big(F_J-\mathcal A(J)^2\big).
\]
The first two maps respect conjugation by $\widehat K$ and its
image on products. Thus $Q$ is an invariant quadratic form.
The path $\pi\exp(tJ)i$ satisfies the hypotheses of
\eqref{eq:ejatrace}. Also $\mathcal A(L_U)=A_0$, so all of $\mathcal A(\mathcal L)$
lies in \eqref{eq:jordanspaces}, which is invariant under local
rotations.

Decompose $\mathcal L$ into real isotypic components, grouping
equivalent irreducible representations together. Inequivalent
components are orthogonal for the polarization of $Q$, by compactness
and Schur's lemma. Outside the disk the five spaces in
\eqref{eq:jordanspaces} have disjoint irreducible types. Indeed the
trivial module, $W$, and the simple adjoint ideals in $\mathfrak k$
are mutually inequivalent, absolutely irreducible real modules.
For the two independent groups their external tensor products remain
absolutely irreducible, and the ordered pair of types distinguishes
them. Pulling back through the surjection from $\widehat K$ preserves
these properties. Each interaction type in the last two spaces occurs
only once in the visible representation. In the disk the last two
spaces are still inequivalent irreducibles, one rotating on each
respective site. The first three spaces are then all trivial modules.

If a component has image in the first three spaces, write
$\mathcal A(J)=D+S$ with $D$ local and skew, $S\in\mathfrak k\otimes\mathfrak k$
symmetric. This includes zero image. Postcomposing the compressed path
with $\exp(-tD)$ preserves its normalization and product positivity
because this is a product of local rotations. The new second derivative
has trace
\[
  \Tr\big(F_J-2D(D+S)+D^2\big)=\Tr F_J-\Tr D^2
\]
since $\Tr(DS)=0$. Equation~\eqref{eq:ejatrace} now gives
$Q(J)\ge\Tr S^2=\|S\|_F^2$.

On an interaction component in the disk every projected vector is
already a simple tensor, so \eqref{eq:ejastrict} gives nonnegativity
and strict positivity for nonzero image. For the other algebras
consider an isotypic component mapping to an interaction type
$V_0=\mathfrak k_a\otimes J_W$, where $\mathfrak k_a$ is a simple
ideal, or to the exchanged type. It has the form $V_0\otimes M_0$
with $M_0$ a real multiplicity space on which the group acts trivially.
By the scalar commutant, $\mathcal A(v\otimes m)=f(m)v$ for a linear functional
$f$ on $M_0$, and the polarized form of $Q$ is the Frobenius inner
product on $V_0$ tensored with a symmetric form $q$ on $M_0$.
Fix any nonzero simple tensor $v=H\otimes J_s$ in $V_0$ or its
exchanged version. Applying \eqref{eq:ejastrict} to the path for
$v\otimes m$ gives, for every $m$,
\[
 \|v\|_F^2 q(m,m)
   \ \ge\ \frac{(n-\beta)\beta}{2T}\|H\|_F^2\|s\|^2 f(m)^2 .
\]
Expanding an arbitrary vector in an orthonormal basis of $V_0$
therefore bounds $Q$ below by a positive constant times
$\|\mathcal A(J)\|_F^2$ on this component. This step needs no physical
operation isolating an individual tensor.

The changing marginal slope gives a nonzero interaction projection
of $\mathcal A(L_U)=A_0$. Summing over the components yields
\[
      0<Q(L_U)
       =-\Tr\big(\pi L E L i-A_0^2\big)
       =-\Tr(BEC).
\]
Adding the discarded contribution $\Tr(B(I-E)C)\le0$ proves
$\ell''(0)<0$.
\end{proof}

\subsection{A sharp comparison using only marginal velocities}

A negative curvature close to zero is inconclusive without a reference
scale. The same probabilities give a scale that changes quadratically
under a change of clock speed, just as the curvature does. For arbitrary
normalized settings $p,p',q,q'$ define
\begin{equation}\label{eq:slopepower}
 \Delta_D=(D_p-D_{p'})|_W,\quad
 \Delta_E=(E_q-E_{q'})|_W,\quad
 S_\Delta=-\Tr(\Delta_D^2)-\Tr(\Delta_E^2).
\end{equation}
The traces are invariant under a change of coordinates. By Lemma~\ref{lem:collision}
the slopes are skew in a common invariant inner product. Consequently
$S_\Delta\ge0$, with strict inequality for some settings by variation.

\begin{corollary}[Observable separation from noncomplex cones]\label{cor:sharp}
Under the isolated contact and slope hypotheses, every noncomplex case
satisfies, for every choice of the four settings,
\begin{equation}\label{eq:sharp}
 -\ell''(0)\ \ge\ \frac{n-2}{4(n-1)} S_\Delta
                  \ \ge\ \frac18 S_\Delta,\qquad n=\dim_{\R}V .
\end{equation}
The dimension-independent constant $1/8$ is optimal.
Thus a strict violation of the first inequality for even one choice
forces a complex density-matrix space on the wire.
\end{corollary}
\begin{proof}
Retain the notation of Theorem~\ref{thm:real}. Set
$\kappa=1+d(r-2)/4$ and $c=(n-\beta)\beta/(2T)$.
Since $\|J_s\|_F^2=\kappa\|s\|^2$ for $s\in W$, the isotypic
estimate just proved gives
$Q(J)\ge(c/\kappa)\|\mathcal A(J)\|_F^2$ on each interaction
component, including the disk. The distinct visible types are
orthogonal in the invariant Frobenius metric. Write the sum of the two
interaction projections of $A_0$ in \eqref{eq:jordanspaces} as
\[
 \sum_j\big(H_j\otimes J_{w_j}+J_{w_j}\otimes K_j\big),
\]
where $(w_j)$ is a trace-orthonormal basis of $W$ and $H_j,K_j$
are derivations. Polarizing the norm identity for $J_s$, adding the
nonnegative contributions of the remaining types and using
$\Tr(B(I-E)C)\le0$ for the minimum-rank projection $E$ gives
\[
 -\ell''(0)\ge c\sum_j(\|H_j\|_F^2+\|K_j\|_F^2).
\]
The marginal difference is
$\Delta_D=\sum_j\langle w_j,p-p'\rangle H_j|_W$ and likewise for
$\Delta_E$ with the $K_j$. The eigenvalues of a normalized state
are nonnegative and sum to one. Self-duality thus gives
$\|p-p'\|^2\le2$ and the same estimate for $q,q'$. Derivations
annihilate $e$ and are skew. By Cauchy--Schwarz,
$S_\Delta\le2\sum_j(\|H_j\|_F^2+\|K_j\|_F^2)$.
Finally,
\[
 2c-\frac{n-2}{n-1}
 =\frac{(n-2-\beta)((n-1)\beta-n)}{(n+\beta)(n-1)}\ge0 .
\]
For rank two the first factor vanishes. For $r\ge3$ we have
$n-\beta\ge 3$, $n\ge6$ and $\beta\ge3/2$. This proves both
inequalities since $n\ge3$.

\paragraph{Attainment on a real two-level system.}
Use real quantum theory on powers of a rebit. Put
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad J=XZ .
\]
Take orthogonal conjugation by $\exp(tJ\otimes Z)$, a variant
of the rebit collision in \cite[Supplemental Material, rebit example]{collision}
with the control projector replaced by its traceless part up to scale
and sign. Partial traces give
$D_p=\Tr(Zp)[J,\cdot]$ and $E_q=0$, since $J$ has zero pairing
with every symmetric matrix. The commutator sends $X$ to $-2Z$
and $Z$ to $2X$, giving real irreducibility on $W$.
For $p=(I+Z)/2$ and $p'=(I-Z)/2$ this gives $S_\Delta=32$.
The product span in the real symmetric pair space has orthogonal
complement $\R(J\otimes J)$. For $L=[J\otimes Z,\cdot]$,
\[
 L(J\otimes J)=2I\otimes X,\qquad L(I\otimes X)=-2J\otimes J .
\]
The orthogonal complement of this plane is invariant and
lies in the product span. Its motion has determinant one, so
$\det(\pi T_t i)=\cos(2t)$ and $-\ell''(0)=4=S_\Delta/8$.
\end{proof}

The comparison selects the local cone. The equality arguments for the
Hamiltonian form and for the structure of the pair below retain the
exact assumption $\ell''(0)=0$. In experimental use a strict violation
must include errors in both derivatives and in the short-time extrapolation.

\section{Curvature and local actions on a complex matrix wire}\label{sec:higher}

An affine identification of the one-wire base with the density matrices
extends by homogeneity to a linear identification of its cone. Write
$V=\Herm_d(\C)$ with $u=\Tr$, $\omega=I/d$ and $W$ the traceless subspace.
We use $V\otimes_{\R} V=\Herm_{d^2}(\C)$ for the product coordinates.
Positivity of a physical state implies nonnegativity on products of
positive matrices by Lemma~\ref{lem:effect}. Its product coordinates
need not form a positive semidefinite matrix.

\begin{theorem}[Matrix wires with one spectator]\label{thm:higher}
Suppose $d\ge2$ and assume isolated reversible contact and the marginal
slope hypotheses of Lemma~\ref{lem:cartan}. Then $\ell''(0)\le0$.
At equality the visible generator is a Hamiltonian commutator, possibly
after transposing the second tensor coordinate on both input and output.
The Hamiltonian has a nonzero interaction part.

At equality, under the three-wire condition, there are two commuting actions of $\mathrm{SL}_d(\C)$
by cone automorphisms of the pair. Each lifts the congruence
$X\mapsto gXg^*$ on its own site, preserves $P$ and $K$, and belongs
together with its inverse to the simultaneous closure of rescaled
one-wire events with zero and one spectator.
\end{theorem}

\subsection{A bound on the second derivative}

We first establish a quadratic inequality on the entire Lie algebra of
automorphisms of the isolated pair base. This will allow several
conjugated contacts to be used together. For a generator $J$ in this
algebra set
\[
 R(t)=\pi e^{tJ}i,\qquad A=R'(0),\qquad F=R''(0),\qquad
 Q(J)=-\Tr(F-A^2).
\]
Within this calculation $A$ denotes the compressed slope.
Operator traces are taken on the real space on which
the operator acts. For $J=L$ we have $A=A_0$ and
$Q(L)=-\Tr(BC)=-\ell''(0)$. For every $J$ the table $R(t)$ preserves
trace and is nonnegative against positive product tests on product
preparations for both signs of $t$.

\paragraph{The possible first derivatives.}
Write $\mathrm i$ for the imaginary unit. For Hermitian $H$ put
\[
  \mathcal D_H(X)=-\mathrm i[H,X],\qquad
  \mathcal J_H(X)=(HX+XH)/2.
\]
The local cone Lie algebra is the sum of these two spaces, skew and
self-adjoint respectively for the trace inner product. To recall why,
both types generate congruences. From any cone generator $Y$ subtract
$\mathcal J_{Y(I)}$. The remainder generates unital order automorphisms.
These preserve projections as the extreme points of $[0,I]$ and preserve
orthogonality since two projections are orthogonal exactly when their
sum is a projection. Spectral decomposition and polarization then give
preservation of the Jordan product.

For completeness, along a smooth path of these unital maps through the
identity, align the images of the diagonal rank-one projections with
the original ones by a smooth unitary near time zero. This can be done
by projecting and normalizing the original basis vectors. The adjusted
maps preserve each real plane $zE_{ab}+\bar z E_{ba}$, $a\ne b$, by
Jordan multiplication with the diagonal projections. Squaring shows
that they preserve $|z|$, so near zero they act by phases $c_{ab}$,
with $c_{ba}=\bar c_{ab}$. Taking Jordan products on triples of distinct
indices gives $c_{ab}c_{bc}=c_{ac}$. Thus $c_{ab}=w_a\bar w_b$ for
unit phases $w_a$, also for $d=2$. Differentiating the resulting unitary
conjugations gives the asserted commutators.

Every one-site slice of $A$ belongs to this cone Lie algebra. Indeed
insert an interior state $p$ on the other site and condition its output
on a nonzero positive row $f$. The resulting positive maps divided by
$f(p)$ start at the identity. Euler products for either sign of $t$
give inverse positive exponentials of their derivative. Varying $p,f$
and using linearity gives all slices. Applying this on both sites puts
$A$ in the tensor square of the local Lie algebra, by expanding in
operator bases extending bases of that algebra. The trace row annihilates
commutators and sends $\mathcal J_H$ to the row represented by $H$.
Trace preservation therefore removes the entire term with two Jordan
multiplications.

For an orthonormal basis $(s_j)$ of $W$ we obtain
\begin{equation}\label{eq:matfirst}
\begin{aligned}
 A={}&S+\mathcal D_{P_0}\otimes\id+\id\otimes\mathcal D_{Q_0}\\
     &+\sum_j\big(\mathcal D_{P_j}\otimes\mathcal J_{s_j}
              +\mathcal J_{s_j}\otimes\mathcal D_{Q_j}\big).
\end{aligned}
\end{equation}
All $P_j,Q_j$, including those indexed by zero, are traceless Hermitians.
The symmetric operator $S$ is a sum of terms
$\mathcal D_H\otimes\mathcal D_{H'}$. In particular $\Tr A=0$.
Define
\[
 M_1=\sum_j P_j\otimes s_j,\qquad
 M_2=\sum_j s_j\otimes Q_j,\qquad M_\pm=(M_1\pm M_2)/2 .
\]
For partial transpose $\Theta$ on the second coordinate, the sum in
\eqref{eq:matfirst} equals
\begin{equation}\label{eq:twosigns}
             \mathcal D_{M_+}+\Theta\mathcal D_{\Theta M_-}\Theta .
\end{equation}
Indeed the commutator for a simple tensor $H\otimes H'$ is
$\mathcal D_H\otimes\mathcal J_{H'}+\mathcal J_H\otimes\mathcal D_{H'}$.
Transposing the second matrix and conjugating the map by $\Theta$
reverses the sign of the second summand.

\paragraph{Lower bounds at a pure product.}
For $p=xx^*$ and $q=yy^*$ with unit $x,y$, let $U_p$ denote the
off-diagonal Hermitian blocks for $p,I-p$, with orthogonal projection
$\Pi_p$, and likewise for $q$. Since
$\mathcal D_H p\in U_p$ and
$\mathcal J_H p=\Tr(Hp)p+\Pi_pH/2$, we have
\[
 A(p\otimes q)=h\otimes q+p\otimes k+Z,\quad
 h\in U_p,\quad k\in U_q,\quad Z\in U_p\otimes U_q .
\]
Put $p_0=p$, $p_1=I-p$ and likewise for $q$. Write
$d_{ab}=\Tr[(p_a\otimes q_b)F(p\otimes q)]$. With Hilbert--Schmidt
norms we claim
\begin{equation}\label{eq:matcost}
 d_{10}\ge\|h\|^2,\qquad d_{01}\ge\|k\|^2,\qquad
 d_{11}\ge\|Z\|^2 .
\end{equation}
For a smooth positive semidefinite matrix path $D(t)$ on both sides
of zero with $D(0)=\mu p$, $\mu>0$, every unit $x'\perp x$ satisfies
\begin{equation}\label{eq:minor}
 \langle x'|D''(0)|x'\rangle\ge
          2|\langle x'|D'(0)|x\rangle|^2/\mu .
\end{equation}
The complementary diagonal has zero first derivative at its minimum,
so this follows by expanding the two-dimensional principal minor.
Conditioning the second output of $R(t)(p\otimes q)$ on $q$ gives
such a path with $\mu=1$ and derivative $h$. Sum over an orthonormal
basis of $x^\perp$ to obtain the first bound. Exchange gives the second.

For a unit $y'\perp y$ condition instead on the projector of
$\sqrt{\epsilon}\,y+e^{\mathrm i\phi}\sqrt{1-\epsilon}\,y'$,
where $0<\epsilon<1$. Now $\mu=\epsilon$. Put
\[
 u_1=\langle x'y'|Z|xy\rangle,\qquad
 u_2=\langle x'y|Z|xy'\rangle .
\]
The off-diagonal derivative in \eqref{eq:minor} divided by
$\sqrt{\epsilon}$ tends to
$e^{-\mathrm i\phi}u_1+e^{\mathrm i\phi}u_2$ as $\epsilon\downarrow0$.
Optimizing the phase gives
\[
 \langle x'y'|F(p\otimes q)|x'y'\rangle
                 \ge 2(|u_1|+|u_2|)^2 .
\]
Summing in complementary orthonormal bases proves the last bound,
since each block of $Z$ contributes $2(|u_1|^2+|u_2|^2)$ to its
squared norm. Equality forces $u_1u_2=0$ for every choice of $x',y'$.

\paragraph{Averaging.}
Put $n=d^2$ and $\tau=d(d+1)$. Average over independent uniform pure
projectors. On the real space $V$, write $p^{\mathsf T}$ for the row
$\langle p,\cdot\rangle$. The operator $\mathbb E\,pp^{\mathsf T}$
acts by $1/d$ on the scalar line and $1/\tau$ on $W$. Indeed it is
invariant under unitary conjugation, has trace one, and $W$ is irreducible
by simplicity of $\mathfrak{su}(d)$. Since $\mathbb E p=I/d$,
\[
  \id_V=\mathbb E\big[(np-d(I-p))p^{\mathsf T}\big].
\]
Taking the tensor square in the trace of $F$ and using
$d_{00}+d_{10}+d_{01}+d_{11}=0$ gives
\[
 -\Tr F=n\tau\,\mathbb E(d_{10}+d_{01})
                +(n-d)\tau\,\mathbb E d_{11}.
\]
Use $\|\cdot\|_F$ for the Frobenius norm of a linear map in the trace
metric. Let $S_0=\|\mathcal D_{P_0}\|_F^2+\|\mathcal D_{Q_0}\|_F^2$
and let $S_1$ be the sum of the corresponding quantities over $j>0$.
Then
\begin{align*}
 \mathbb E(\|h\|^2+\|k\|^2)&=S_0/\tau+S_1/\tau^2,\\
 \mathbb E\|Z\|^2&=dS_1/(2\tau^2)+\|S\|_F^2/\tau^2,\\
 \Tr(A^2)&=-nS_0-dS_1/2+\|S\|_F^2 .
\end{align*}
For the first identity use
$h=\mathcal D_{P_0}p+\sum_j\Tr(s_jq)\mathcal D_{P_j}p$
and its counterpart for $k$. For the second, the two skew interactions
contribute
\[
 \tfrac12\sum_j\big(\mathcal D_{P_j}p\otimes\Pi_qs_j
                  +\Pi_ps_j\otimes\mathcal D_{Q_j}q\big)
\]
to $Z$. On $W$ we have $\mathbb E\Pi_p=(2d/\tau)\id_W$ by its rank
$2(d-1)$. The two sums are orthogonal in expectation since
$\mathbb E\langle\mathcal D_Hp,\Pi_p s\rangle
 =\langle\mathcal D_H(I/d),s\rangle=0$.
The same identity on one site kills their cross terms with
$S(p\otimes q)$. This last vector has mean squared norm
$\|S\|_F^2/\tau^2$ since $S$ kills tensors with a scalar factor.
For the third identity, diagonalizing $s$ gives
$\|\mathcal J_s\|_F^2=d\|s\|^2/2$ for $s\in W$.
Polarization gives the corresponding inner products.
The identity map is orthogonal to $\mathcal J_s$ for every $s\in W$,
and skew operators are orthogonal to symmetric ones. Thus the four skew groups of terms
in \eqref{eq:matfirst} are mutually orthogonal.
Substitution yields
\begin{equation}\label{eq:matloss}
\begin{aligned}
 Q(J)={}&n\tau\,\mathbb E(d_{10}+d_{01}-\|h\|^2-\|k\|^2)\\
        &+(n-d)\tau\,\mathbb E(d_{11}-\|Z\|^2)
                 +\frac{2d}{d+1}\|S\|_F^2\ \ge0 .
\end{aligned}
\end{equation}

\subsection{Equality and the choice of transpose}

If $Q(J)=0$, then $S=0$ and all inequalities in \eqref{eq:matcost}
are equalities at every $p,q$ by continuity and full support. In
particular $u_1u_2=0$ for every pair of orthonormal two-frames.
By \eqref{eq:twosigns},
\[
 u_1=-\mathrm i\langle x'y'|M_+|xy\rangle,\qquad
 u_2=-\mathrm i\langle x'\bar y'|\Theta M_-|x\bar y\rangle .
\]
These functions are real analytic on the product of the two complex
frame manifolds, connected as images of the unitary groups. If one is
nonzero somewhere, the other vanishes on an open set and therefore
everywhere. The matrices $|x\rangle\langle x'|$ for orthogonal unit
vectors span the complex traceless matrices. They include the off-diagonal
units, and the pairs $(e_a\pm e_b)/\sqrt2$ also give the diagonal
differences after removing off-diagonal terms. Both $M_+$ and
$\Theta M_-$ have zero partial traces. Consequently $M_+=0$ or $M_-=0$.
The local commutators remain local commutators under $\Theta$.
Thus $A$ is a Hamiltonian commutator in one of the two orientations.
For $J=L$ the interaction cannot vanish, since the local terms alone
would make the marginal slopes independent of the setting.

We record the order of agreement at a zero probability. Put
$R_0(t)=e^{tA}$ in the original product coordinates. This path acts by
unitary conjugation in the selected orientation and has the same first
derivative as $R(t)$. It is positive against product tests on product
inputs. The computation of \eqref{eq:matloss} uses only those
positivities, normalization and the form of the derivative, so it
applies to this path with $F_0=A^2$ and zero left side. In particular
its $d_{ab}$ equal those of $R$.

For rank-one projectors $p',q'$ we claim that
\begin{equation}\label{eq:orthagree}
 \Tr\!\left[(p'\otimes q')(R(t)-R_0(t))(p\otimes q)\right]
   =O(t^3)\qquad\text{if }\Tr(p'p)\Tr(q'q)=0 .
\end{equation}
Take $p'=x'x'^*$ with $x'\perp x$ and $\Tr(q'q)>0$.
Condition the comparison path on $q'$. It gives a smooth positive
multiple of a rank-one projector $p(t)$ through $p$, since a pure
bipartite vector contracted with a vector is a vector. A possible
transpose only conjugates the corresponding input and test vectors.
Thus every minor used in \eqref{eq:minor} vanishes for the comparison
path. The actual conditional has the same value and first derivative.
By \eqref{eq:minor} the pairing of $F-F_0$ with this input and test
is nonnegative. This persists for $\Tr(q'q)=0$ by continuity.
Sum over bases of $x^\perp$ and the entire second space. The sum is
zero by equality of $d_{10}$ and $d_{11}$ for the two paths. Hence
each summand is zero. Exchanging the sites proves the remaining case
of \eqref{eq:orthagree} by analyticity. Since the map difference
starts at order two, the estimate also holds for smooth inputs and tests
through the indicated initial projectors. In particular
\begin{equation}\label{eq:highernull}
 \Tr[((I-p(t))\otimes q')R(t)(p\otimes q)]=O(t^3)
               \qquad\big(\Tr(q'q)>0\big).
\end{equation}
Indeed the comparison term is identically zero and the initial
complement is a sum of rank-one projections perpendicular to $p$.

\subsection{Lifting the local congruences with one spectator}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:higher}]
The sign and Hamiltonian assertions follow from \eqref{eq:matloss}
and its equality case for $J=L$. Assume equality and the three-wire condition. We use only positive times on the triple.

\smallskip\noindent\emph{Simultaneous actions.}
For each actual one-wire event take its two linear actions, on the
isolated wire and on that wire with one untouched spectator. Write
$\mathcal Q_1$ for the closure of all nonnegative multiples of these
tuples, with the same multiplier in both components. It is closed under
composition and positive sums by randomization. Write $\operatorname{pr}$
for projection onto the isolated component. Discarding the spectator
commutes with application of the event, and this identity passes to
limits. In particular if a tuple in $\mathcal Q_1$ preserves mass on
the isolated wire, its second component preserves mass on the pair.

In the product of the two endomorphism spaces define
\[
 \mathfrak w=\{Y:e^{tY}\in\mathcal Q_1\text{ for all }t\ge0\},
 \qquad \mathfrak a=\mathfrak w\cap(-\mathfrak w).
\]
The Lie product formula makes $\mathfrak w$ a closed convex cone.
The invertible tuples in $\mathcal Q_1$ whose inverses are also in
$\mathcal Q_1$ form a closed subgroup relative to the product of the
general linear groups. Its Lie algebra is $\mathfrak a$ and its
conjugations preserve $\mathfrak w$. Scalar dilations supply the identity
generator in $\mathfrak a$. We shall use the implication
\begin{equation}\label{eq:nilwedge}
 Y\in\mathfrak w,\qquad \operatorname{pr}Y=0,\qquad
 Y\text{ nilpotent}\quad\Longrightarrow\quad Y=0 .
\end{equation}
Indeed $e^{tY}$ preserves both compact spanning bases for $t\ge0$,
so it is bounded. A bounded matrix polynomial on this half-line is
constant.

\smallskip\noindent\emph{Two signs from a nearly orthogonal test.}
Use the second site as a probe, preparing $p=xx^*$ and testing with
$f_\epsilon=(y+\epsilon x)(y+\epsilon x)^*$ for orthogonal unit vectors
$x,y$ and real $\epsilon$. By Lemma~\ref{lem:effect} this test is a
limit of rescaled outcomes. Its contraction on an extension is determined
by its local row. Indeed testing the remaining system first gives a
conditional input on the probe, and the tests on the remaining system
span. This also proves continuity of contraction in the probe row.

Let $N(t,\epsilon)$ denote the tuple obtained by supplying the probe,
applying the contact for time $t$ and contracting on $f_\epsilon$.
It belongs to $\mathcal Q_1$, starts at $\epsilon^2\id$ in both
components and has right derivative $G(\epsilon)$ in time at zero.
Both actions are analytic from the right, by the finite-dimensional
continuous semigroup law. At $\epsilon=0$ the isolated derivative
vanishes. Every pairing with a positive input and test starts at zero
and is nonnegative for either sign of time on the isolated pair.
On any fixed positive input with a spectator, discarding that spectator
first now bounds the output mass by $O(t^2)$. Positivity and the compact
base give the same norm bound. Hence $G(0)=0$ in both components.
The test is quadratic in $\epsilon$, so
$G(\epsilon)=\epsilon Z+O(\epsilon^2)$.
For $\epsilon\ne0$, Euler products of $N(t,\epsilon)/\epsilon^2$
give $G(\epsilon)/\epsilon^2\in\mathfrak w$. Multiplying by
$|\epsilon|$ and taking the two one-sided limits gives $Z\in\mathfrak a$.

On the isolated wire this extracts from $A_0$ the probe functional
\[
 X\longmapsto\Tr[(xy^*+yx^*)X(xx^*)]
\]
on the local cone Lie algebra. The common kernel of these functionals
is precisely the scalar maps. In fact write $X(v)=Dv+vD^*$ by the
congruence description above. Varying the phase of $y$ forces
$y^*Dx=0$ for every $y\perp x$. Thus $D$ preserves every complex line
and is scalar. In finite dimension the functionals therefore span the
annihilator of $\id$.

At equality $M_2=\pm M_1$ and $M_1\ne0$. Write
$M_1=\sum_a H_a\otimes G_a$ with both lists real-linearly independent
in $W$, as supplied by a rank factorization. The interaction in
\eqref{eq:matfirst} is
$\sum_a(\mathcal D_{H_a}\otimes\mathcal J_{G_a}
 \mathbin{\pm}\mathcal J_{H_a}\otimes\mathcal D_{G_a})$.
The probe operators $\mathcal J_{G_a},\mathcal D_{G_a}$ are linearly
independent modulo $\id$, by their symmetry types and traceless
parameters. Hence linear combinations of the extracted slices give
both $\mathcal D_{H_a}$ and $\mathcal J_{H_a}$ in
$\operatorname{pr}\mathfrak a$. A scalar contribution from the local
probe motion can be subtracted using the identity generator.

\smallskip\noindent\emph{Transport by forward lifts.}
Write $\rho(X)v=Xv+vX^*$ for the real Lie algebra representation of
$\mathfrak{sl}_d(\C)$ on $V$. It is faithful because its kernel on
all complex matrices consists of imaginary scalars. The real subspace
\[
 \mathcal H=\{H\in W:\rho(H),\rho(\mathrm i H)
                                 \in\operatorname{pr}\mathfrak a\}
\]
is nonzero by the preceding slices. We prove it is invariant under every
marginal slope. By Lemma~\ref{lem:collision} these slopes generate
trace-preserving cone automorphisms. Each is therefore $\rho(\mathrm i R)$
for some $R\in W$. It has a lift $Y\in\mathfrak w$, obtained by supplying
the chosen setting, applying the contact and discarding the setting,
then taking Euler products at both widths. This works in either order
of ports. We have no inverse assumption on this lift.

Fix $0\ne H\in\mathcal H$. Take $J_1,J_2\in\mathfrak a$ above
$\rho(H),\rho(\mathrm i H)$ respectively. The group generated by $J_2$
has compact closure because it preserves mass and both bases in both
directions. Average $J_1$ under conjugation by this closure. Its
projection is unchanged because the two projected generators commute,
and now $[J_1,J_2]=0$.

Decompose $Y$ into generalized eigenspaces of $\operatorname{ad}J_1$
over $\C$, grouping terms by the real parts of their eigenvalues.
Suppose the largest real part present is $\lambda>0$. Let $m$ be the
largest polynomial degree multiplying an exponential of real part
$\lambda$ in $\exp(s\operatorname{ad}J_1)Y$. Along a sequence
$s\to\infty$ on which all the finitely many phases return to one,
\[
 Z=\lim e^{-\lambda s}s^{-m}\exp(s\operatorname{ad}J_1)Y
\]
exists, is nonzero and belongs to $\mathfrak w$. Such a sequence exists
by recurrence in a finite torus, and leading terms from distinct
eigenspaces cannot cancel. Every tuple in the real-part $\lambda$
space is nilpotent. Indeed conjugation by $e^{-sJ_1}$ takes it to
zero as $s\to\infty$ and preserves the characteristic polynomials of
both components. Thus $\operatorname{pr}Z\ne0$ by \eqref{eq:nilwedge}.

Projection intertwines the adjoint actions. Since $\rho(H)$ is
self-adjoint, $\operatorname{ad}\rho(H)$ is diagonalizable with real
spectrum. A positive polynomial degree $m$ would therefore give
$\operatorname{pr}Z=0$. Thus $m=0$ and $Z$ is the entire real-part
$\lambda$ component of $Y$. Its projection is $\rho(X_\lambda)$,
where $X_\lambda$ is the component of $\mathrm i R$ with
$[H,X_\lambda]=\lambda X_\lambda$. This follows from the Lie
homomorphism property of $\rho$ and the real spectrum of
$\operatorname{ad}H$ on complex matrices.

Conjugation by $\exp(\pi J_2/\lambda)$ reverses the sign of this
projection, since $\exp(s\operatorname{ad}(\mathrm iH))X_\lambda
=e^{\mathrm i s\lambda}X_\lambda$. The conjugate remains in the same
real-part space because $J_1,J_2$ commute. Adding it to $Z$ gives a
nilpotent tuple in $\mathfrak w$ with zero projection. It vanishes by
\eqref{eq:nilwedge}, so $-Z\in\mathfrak w$ and $Z\in\mathfrak a$.
Subtract $Z$ from $Y$. The remainder still belongs to $\mathfrak w$,
its projection belongs to the image of $\rho$, and its other frequency
components are unchanged. In subsequent steps the projected matrix
inside $\rho$ need only be traceless, with no skew-adjointness condition.
Here $\rho$ is real linear and we use the real eigenspaces of
$\operatorname{ad}H$ on complex matrices. Repeat on the remaining
positive real parts, then use $-J_1,-J_2$ and $-H$ for the negative ones. We obtain
$\rho(X_\lambda)\in\operatorname{pr}\mathfrak a$ for every nonzero
frequency of the original projection. Conjugation by
$\exp(\pi J_2/(2\lambda))$ gives $\rho(\mathrm i X_\lambda)$ as well.
Since $[\mathrm iR,H]=-\sum_\lambda\lambda X_\lambda$, it follows that
$[\mathrm iR,H]\in\mathcal H$. This is the action of the marginal
slope on $H$. Irreducibility gives $\mathcal H=W$.

\smallskip\noindent\emph{Integration.}
The image of $\mathfrak a$ thus contains
$\rho(\mathfrak{sl}_d(\C)_{\R})$. Take its inverse image in
$\mathfrak a$ and a Levi decomposition \cite{knapp}.
The solvable radical has zero image in this real simple algebra.
One simple summand of a Levi factor must map onto it, hence
isomorphically. The resulting Lie algebra section integrates from the
simply connected group $\mathrm{SL}_d(\C)$ into the tuple group.
The isolated action is $X\mapsto gXg^*$ by agreement of differentials
and connectedness. The pair action is parametrized by
$\mathrm{SL}_d(\C)$. We have not assumed that its center acts trivially on $K$.

Place the lift on either site of the pair. The two actions commute by
interchange for the approximating events and passage to limits.
If $\widetilde g$ denotes the lift on the first site and
$\operatorname{Ad}_g(X)=gXg^*$, then
\[
 \widetilde g\,i=i(\operatorname{Ad}_g\otimes\id),\qquad
 \pi\widetilde g=(\operatorname{Ad}_g\otimes\id)\pi .
\]
The first identity follows on product inputs and the second by
testing the untouched site first. The corresponding identities hold
on the other site. They give the asserted invariant spaces, and the
special unitary subgroups act by base automorphisms.
\end{proof}

\section{Rank-one probes and transfer between the two subspaces}\label{sec:cycle}

Let $V=\Herm_d(\C)$, $P_0=V\otimes_{\R}V$ and $K=\ker\pi$.
We use $i$ for the inclusion of $P_0$ in the pair space and
$\mathrm i$ for the imaginary unit. The two maps at issue are
\[
 C=(I-i\pi)Li:P_0\longrightarrow K,\qquad
 B=\pi L|_K:K\longrightarrow P_0.
\]
The difficulty is that even a rank-one operation on an isolated wire
can act on coordinates in $K$ when another wire is present. We construct
a family of such operations whose real span contains the identity on
the \emph{whole} pair. The linear combinations will only be used to
infer identities between maps.

\begin{theorem}[The transfer block is zero or injective]\label{thm:cycle}
Assume a complex matrix wire of order $d\ge2$, the marginal slope
hypotheses of Lemma~\ref{lem:cartan}, isolated reversible contact
with $\ell''(0)=0$ and the three-wire condition,
as for the local lifts in Theorem~\ref{thm:higher}.
Put $\theta=i(\omega\otimes\omega)$ with $\omega=I/d$.
\begin{enumerate}
\item Either $C=0$ or $C$ is injective on $P_0$. In particular $C=0$ under
$L\theta=0$ or either full return in \eqref{eq:bias}. The alternative $C\ne0$ requires $\dim
V_{AA}\ge2d^4$.
\item If $\theta$ is interior in the pair cone, then $B=0$, without any full return
or stationarity requirement.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Choosing a short sequence of contacts.}
Place the active data wire at the first port and a fresh probe at the
second. Work in the orientation of Theorem~\ref{thm:higher}. If it
uses a transpose at the second port, transpose the initial probe
matrix and the final probe effect in the physical prescriptions.
This is a change of product coordinates only. It requires no
transposition on $K$.

On the isolated active pair, conjugate $L$ by the lifted local special
unitaries. Their action on the interaction Hamiltonian is ordinary
unitary conjugation on each factor, with complex conjugation of the
second unitary in the transposed orientation. The interaction part is
nonzero by the variation of the marginal slopes. Its orbit spans the
tensor product of the two traceless Hermitian spaces. Indeed each
adjoint module is absolutely irreducible by simplicity of its
complexification, and the groups on the two sites act independently.
The orbit has mean zero, hence zero is interior to its convex hull.
Otherwise a supporting functional would have one sign on the orbit
and zero average, contradicting spanning. Thus any prescribed
interaction can be realized to first order by a finite word
\[
 W(t)=e^{c_m tJ_m}\cdots e^{c_1 tJ_1},\qquad
 J_j=G_j L G_j^{-1},\quad c_j\ge0,
\]
where $G_j$ are the lifted local controls. The resulting Hamiltonian $H_*$ may contain additional local
terms. The construction below accommodates whatever local terms arise.

Write $J=\sum_j c_j J_j$. On the Lie algebra of isolated base
automorphisms the quadratic form
\[
 Q(Y)=-\Tr\!\left(\pi Y^2 i-(\pi Yi)^2\right)
\]
is positive semidefinite by \eqref{eq:matloss}. Every $G_j$ preserves both $i(P_0)$
and $K$, so $Q(J_j)=Q(L)=0$. The null space of this form is linear,
hence $Q(J)=0$. Formula~\eqref{eq:orthagree} applies to $e^{tJ}$.
Moreover
\[
 W''(0)-J^2=\sum_{k>j} c_kc_j[J_k,J_j].
\]
Each bracket generates isolated base automorphisms. Its compressed
pairing between orthogonal product projectors is zero by differentiating
a nonnegative function at an interior zero of the time interval. Consequently
the compression of $W(t)$ agrees in the chosen orientation with
$\operatorname{Ad}_{\exp(-\mathrm i tH_*)}$ to first order as a map
and to second order at every such product zero, where
$\operatorname{Ad}_M(X)=MXM^*$. The second assertion still holds for
smoothly moving inputs and tests through that zero, since the map
difference starts at order two.

\emph{A fixed extension of the word.}
Keep the other data wire as spectator. For each local control and
its inverse, take an approximating sequence of rescaled events for
the one-spectator lift of Theorem~\ref{thm:higher}. On the triple
there is a convergent subsequence. Indeed, discarding both spectators
first bounds the output mass on a spanning set of normalized inputs
by the bounded isolated mass rows. Compactness of the normalized base
then bounds the matrices. Each limit preserves the corresponding
product, conditioning and discard identities by continuity.
Choose such extensions once for all probe parameters. The limits
representing inverse controls need not be inverses on the triple.
At time zero, on an arbitrary data pair with an independent probe,
the data controls act by their prescribed lifts on the pair and the
probe controls act on the independent probe. They cancel in inverse
pairs on these inputs. By linearity this includes inputs in $K$
with an independent probe. The extended word is right analytic in $t$,
being a product of fixed maps and finite-dimensional continuous
semigroups. Only forward contacts have been used on the triple.

Supply the probe in $rr^*$ and test it with $l_t^*l_t$, where
\[
 l_t=j+t a m,\qquad jr=0,\quad mr=1,\quad a\in\C .
\]
The preparation can be unnormalized. By Lemma~\ref{lem:effect}
the positive rows are limits of rescaled outcomes. On an extension
their contractions are determined by conditioning against a spanning
family of outcomes on the remaining system. Denote the resulting
positive map on the two data wires by $K_t$. On the isolated data
wire the comparison amplitude is
\[
 (I\otimes l_t)e^{-\mathrm i tH_*}(I\otimes r)=tM+O(t^2),\qquad
 M=aI-\mathrm i(I\otimes j)H_*(I\otimes r).
\]
All pure data inputs and pure data tests give product zeros at
$t=0$ because $jr=0$. The second-order agreement and spanning
therefore give the isolated map $t^2\operatorname{Ad}_M+O(t^3)$.

Discarding the untouched data wire first bounds the output mass of
$K_t$ on each state by $O(t^2)$. Compactness bounds the output norm
by a constant times its mass. By spanning and analyticity we obtain
a positive map $F$ satisfying, for action on the first data site,
\[
 K_t=t^2 F+O(t^3),\qquad
 \pi F=(\operatorname{Ad}_M\otimes\id)\pi,\qquad
 F i=i(\operatorname{Ad}_M\otimes\id).
\]
The identities follow by testing the untouched wire first and by
supplying independent inputs, respectively. The same construction
acts on the second data site using a permutation. Every probe is
removed before supplying the next.

\emph{Probe dependence of the full pair map.}
Fix any real pair input $x$ and real output functional $b$ on that
pair. Contract the extended word against $b$, leaving a probe matrix
$U(t,rr^*)$ in the chosen orientation. Write $U_k$ for the Taylor
coefficients in $t$, each real linear in $rr^*$. Since
$U_0(rr^*)=b(x)rr^*$, the quadratic coefficient is
\[
 bFx=jU_2(rr^*)j^*+
       2\operatorname{Re}\bigl(\bar a\,jU_1(rr^*)m^*\bigr)
       +|a|^2 b(x).
\]
For every row $j'$ annihilating $r$ the same mass bound gives
$j'U_1(rr^*)j'^*=0$. Polarization on $r^\perp$ shows that
$jU_1(rr^*)=g r^*$ for some scalar $g$, so the middle term is
$2\operatorname{Re}(\bar a g)$. This calculation allows $x\in K$ and $b$ nonzero on $K$.

\emph{Cyclic shift for $d\ge3$.}
Index a basis by $0,\ldots,d-1$, put $S_0=\sum_{k=0}^{d-2}e_{k+1}e_k^*$,
$S_1=e_0e_{d-1}^*$, and choose as interaction
\[
 H_{\rm int}=D+D^*,\qquad D=\mathrm i S_0\otimes e_0e_1^*+\mathrm i S_1\otimes e_0e_2^*.
\]
Take $r=e_1+z e_2$, $j=e_0^*$, $m=e_1^*$. The local terms contribute an affine
scalar $h(z)$ to $M$. Taking $a=\alpha-h(z)$ gives
\[
 M=\alpha I+N(z),\qquad N(z)=S_0+zS_1,\qquad N(z)^d=zI.
\]
The entries $g,\bar z g$ of $jU_1(rr^*)$ along $e_1,e_2$ have
bidegree at most $(1,1)$ in $z,\bar z$. Thus $g$ is holomorphic
affine. The formula for $bFx$ now makes $F=F_{z,\alpha}$ a
Hermitian quadratic form in $(1,z,\alpha)$ with coefficient of
$|\alpha|^2$ equal to the identity on the entire pair.

For $\lambda\ne0$ set $z=\lambda^d$ and compose $d-1$ such maps at the same site
with $\alpha=-\xi^j\lambda$, $1\le j<d$, $\xi=\exp(2\pi\mathrm i/d)$. Denote the
result by $F_\lambda$. Its isolated matrix
\[
 M_\lambda=\prod_{j=1}^{d-1}(N(\lambda^d)-\xi^j\lambda I)
\]
has rank one. Indeed $e_0$ is cyclic for the weighted shift, so its minimal
polynomial is $X^d-\lambda^d$. Its $d$ distinct eigenvalues are $\xi^j\lambda$,
$0\le j<d$. More explicitly, polynomial division and the shift rule give
\[
 M_\lambda=\sum_{j=0}^{d-1}\lambda^{d-1-j}N(\lambda^d)^j
 =(\lambda^{d-1},\lambda^{d-2},\ldots,1)^{\mathsf T}
      (1,\lambda,\ldots,\lambda^{d-1}).
\]
Indeed its first column is the displayed column, and $M_\lambda N=\lambda M_\lambda$
determines the rest. Set $D_\lambda=M_\lambda^*M_\lambda$. Up to a
common strictly
positive scalar its entries are the monomials
$\bar\lambda^j\lambda^k$, $0\le j,k<d$. Their linear independence
on each open disk shows that the $D_\lambda$ span the real Hermitian
space on every nonempty open parameter set. Moreover, on the full data space the
coefficient of $\lambda^{d-1}\bar\lambda^{d-1}$ in $F_\lambda$ is the identity.
Each step contributes only degrees $0,1,d$ separately in either variable, so this
coefficient uses $|\alpha|^2$ at every step. Applying any real linear functional
annihilating the family on a nonempty open set and extracting that coefficient
shows the real span on that set contains the identity.

\emph{The case $d=2$.}
For $d=2$ choose the interaction $X\otimes X+\delta Z\otimes Z$ with the Pauli
matrices $X,Z$ and $0<\delta<1$. Put $r=(1,z)^{\mathsf T}$, $j=(-z,1)$ and
$m=(1,0)$. Subtract the local scalar polynomial of degree at most two from $\alpha$
as above. Then
\[
 M=\alpha I-\mathrm i(1-z^2)X+2\mathrm i\delta z Z .
\]
Here $F_{z,\alpha}$ is a Hermitian quadratic form in $(1,z,z^2,\alpha)$, again with
identity coefficient at $|\alpha|^2$. Indeed $jU_1(rr^*)$ has entries $g,\bar z g$
of bidegree at most $(2,1)$, so $g$ is a holomorphic quadratic or lower. The term
$jU_2(rr^*)j^*$ has bidegree at most $(2,2)$, and substituting $a=\alpha-h(z)$ in
the other terms gives the asserted degrees. Choose $\alpha(z)$ on a disk as a
holomorphic square root of $-(1-z^2)^2-4\delta^2 z^2$ away from its zeros. This
polynomial has four simple zeros by the factors $1-z^2\pm 2\mathrm i\delta z$. It
follows that $\alpha$ is not rational, since the square of a rational function has
even order at every zero. Thus the four functions $1,z,z^2,\alpha(z)$ are linearly
independent. Also $\det M=\alpha^2+(1-z^2)^2+4\delta^2z^2=0$, and the $X,Z$
coefficients have no common zero, so $M$ has rank one. The Taylor coefficient
vectors of $(1,z,z^2,\alpha(z))$ over all orders at any interior point span $\C^4$, so a Hermitian form vanishing on their
joint values vanishes between every pair of these coefficient vectors, by taking
mixed Taylor coefficients. Applying this observation to any real functional that
annihilates the maps on an open subdisk puts the identity in their real span there.
The row line of the holomorphic rank-one matrix $M=M_z$ is
nonconstant on every subdisk. Otherwise symmetry would force all
the matrices to be proportional, contradicting the varying ratio
of the $X,Z$ coefficients. By the open mapping theorem the row
lines contain an open subset of the projective line. A Hermitian
form vanishing on such a set is zero. Hence $D_z=M_z^*M_z$ again
span the Hermitian space on any open subdisk. Write $F_z$ for the
corresponding $F_{z,\alpha(z)}$.

\emph{Transfer into the kernel of product readout.}
Let $u_{AA}$ be the pair unit. In either construction put
$F=F_\nu^{(2)}F_\lambda^{(1)}$ and $f(y)=\Tr[(D_\lambda\otimes D_\nu)y]$. Here the
superscripts indicate the active data site, and we use
$\lambda,\nu$ for either choice of parameter. For the normalized
product projector $P_*$ determined by the two output rays, the
rank-one formulas give
\[
 \pi F=P_*f\pi,\qquad u_{AA}F=f\pi,\qquad Fi=iP_*f .
\]
In particular $0\le bF\le f\pi$ on the pair cone for each physical binary outcome $b$.

Write $k=b iP_*$ and $D_*=bFC$, identifying $K$ with its inclusion. Let $v$ be any
unit vector in $\ker D_\lambda$, $v'$ a unit vector in its range, and $p(s)$ the
projector on the normalization of $v+s\tau v'$ with arbitrary complex $\tau$. Fix a
pure $q$ with $\Tr(D_\nu q)>0$, and set $y_s=p(s)\otimes q$, $x_s=T_s i y_s$. In
the comparison motion $f$ is a positive multiple of a
product projector row, with the optional local transpose applied
to both inputs and tests. The zeroth-order amplitude is zero.
Expanding the first-order amplitude and using
\eqref{eq:orthagree} for the original contact gives
\[
 f\pi x_s=s^2|a_1\tau+a_0|^2+O(s^3),\qquad a_1\ne0 .
\]
The nonzero coefficient comes from the initial overlap with $v'$ and the nonzero
second-site overlap. If the varying site is transposed, the formula replaces $\tau$
by $\bar\tau$. Since $bF-kf\pi=bF(I-i\pi)$ and $0\le k\le1$, the expression
\[
 bF x_s-k f\pi x_s
 =sD_* y_0+s^2\left[D_* y'_0+
 \tfrac12 bF(I-i\pi)L^2 i y_0\right]+O(s^3)
\]
is bounded in modulus by $f\pi x_s$. Thus $D_* y_0=0$. The bracket is real affine
in $\tau$ and bounded in modulus by $|a_1\tau+a_0|^2$. Its value and both
derivatives vanish at the root, so $D_* y'_0=0$. As $v,\tau$ vary, the $p(0)$ span
all Hermitian matrices
supported on $\ker D_\lambda$, and $p'(0)$ span both real
off-diagonal directions between each such line and the range of
$D_\lambda$. Together these span the kernel of the row
$\Tr(D_\lambda\,\cdot)$. The allowed $q$ span the second space. Exchanging sites gives $D_*\in\R f$.

The two local families of $D$ matrices span on every open
parameter set, as shown above. If $Cy=0$ for any nonzero real product-space vector
$y$, the product rows $f$ therefore have $f(y)\ne0$ on a nonempty open product of
parameter sets. The proportionality just proved forces $D_*=0$ there. On that set
the span of each site's probes contains the identity.
Expanding the two identities in the same order as the factors in
$F$ gives $bC=0$, without any commutation assumption on the
probes. Separation by the joint outcomes proves $C=0$. Otherwise injectivity gives $\dim K\ge d^4$.
Stationarity puts $\omega\otimes\omega$ in $\ker C$. Either full
return likewise gives a nonzero kernel vector, since $Li$ then
takes $V\otimes\eta$ or $\zeta\otimes V$ into $i(P_0)$. This proves (1).

\emph{Transfer out of the kernel of product readout.}
For (2), take $w\in K$ and choose $\epsilon>0$ with $\theta\pm\epsilon w\ge0$. We have $Fw\in K$ and
$F\theta=f(\omega\otimes\omega)iP_*$. Apply $F$ and then $T_s$
to the two positive inputs. For every product projector row $r_s$,
\[
 |r_s\pi T_s Fw|\le
 \epsilon^{-1} f(\omega\otimes\omega)\, r_s\pi T_s iP_* .
\]
Use the same variation, now on the testing side, starting with the first vector
orthogonal to the first output ray of $P_*$, moving towards that ray, and testing
the second site with nonzero overlap. Taking the complex conjugate of the amplitude
if necessary, the right side is again a positive constant times
$s^2|a_1\tau+a_0|^2+O(s^3)$ with $a_1\ne0$. On the left we have
\[
 r_s\pi T_s Fw=s\,r_0 BFw+
 s^2\left(r'_0 BFw+\tfrac12 r_0\pi L^2 Fw\right)+O(s^3).
\]
The same affine argument gives $r_0 BFw=r'_0 BFw=0$. Varying the rows and
exchanging sites yields $BFw\in\R P_*$. Normalization gives $\Tr(BFw)=0$, so
$BFw=0$. Interpolation on both sites proves $B=0$.
\end{proof}

\section{Matrix copies and the sharp dimension gap}\label{sec:copies}

The probes also determine the representation carried by any remaining coordinates.
This conclusion concerns the linear space and the first derivative. It does not
specify the full state cone.

\begin{theorem}[Matrix copies on the pair]\label{thm:copies}
Under the hypotheses of Theorem~\ref{thm:cycle}, put $P_0=V\otimes V$ in the
original product coordinates. For the two commuting lifts of
Theorem~\ref{thm:higher} there are a real space $M$, a vector $a\in M$ and a row
$v\in M^*$ with $v(a)=1$ such that
\[
 V_{AA}\simeq P_0\otimes M,\qquad
 i(X)=X\otimes a,\qquad
 \pi=\id_{P_0}\otimes v .
\]
On this space each local lift is its ordinary matrix congruence on the indicated
site and the identity on $M$. With $A_0=\pi Li$, there is a fixed $c\in\ker v$ such
that
\[
              L i(X)=i(A_0 X)+X\otimes c .
\]
In particular $\dim V_{AA}$ is a multiple of $d^4$. Neither stationarity nor
interiority of the independent blank is required.
\end{theorem}
\begin{proof}
\emph{Bounding the highest weights.}
Restrict first to one lifted $\mathrm{SL}_d(\C)$ and complexify the pair space. The
complexification of its real Lie algebra is the sum of two copies of
$\mathfrak{sl}_d(\C)$, with the real algebra embedded by $X\mapsto(X,\bar X)$. By
complete reducibility and the highest-weight description \cite{fulton,knapp}, each
complex constituent is a tensor product of a polynomial representation on $g$ and
one on $\bar g$. In each factor use the partition with last entry zero, obtained by
subtracting the last entry from all entries since the determinant is one. Write $k$
for the sum of both partition sizes. On a highest vector the matrix
\[
                 g_s=\operatorname{diag}(e^s,\ldots,e^s,e^{-(d-1)s})
\]
has eigenvalue $e^{ks}$. But the lifted operator has norm $O(e^{2s})$ for $s\ge0$.
Indeed on any normalized pair input the output mass is the pairing of $g_s^*g_s$
with the input marginal on this site, by the projection identity for the lift. This
is at most $e^{2s}$, and the compact base spans. Thus $k\le2$.

The possibilities are the trivial module, the defining module, its symmetric and
exterior squares, their conjugates, and the matrix module $g\otimes\bar g$. For
$d=2$ the exterior square is trivial and has $k=0$ in the chosen convention. Use
these decompositions simultaneously on the two sites by complete reducibility for
the product. Fix a rank-one projector $p$ and let $g_\epsilon=I-p+\epsilon p$ for
$0<\epsilon<1$. Multiply the lift of $\epsilon^{-1/d}g_\epsilon$ by
$\epsilon^{2/d}$. This positive map implements congruence by $g_\epsilon$ on the
visible site. In a basis adapted to the line of $p$, a degree-$k$ tensor coordinate
with $j$ indices along that line scales by
\begin{equation}\label{eq:atten}
                         \epsilon^{(2-k)/d+j}.
\end{equation}
For conjugate indices take the conjugate line. The formula follows by multiplying
the $k$ diagonal entries and the overall scalar.

\emph{Using the output of a probe.}
Take any of the one-site probes $F_\lambda$ in Theorem~\ref{thm:cycle}, writing
$\lambda=z$ for the two-dimensional construction. On any positive pair input its
output has marginal proportional to the projector $p$ on the range of the
corresponding rank-one matrix. This follows by the projection identity for the
probe. Apply the scaled lift above to this output. The mass is $O(\epsilon^2)$, so
each complex coordinate is $O(\epsilon^2)$ by compactness. In \eqref{eq:atten}
only $k=j=2$ can survive. By spanning this constraint on the range of $F_\lambda$
holds on the complexification as well. In particular the exterior square cannot
occur in the output. The remaining possibilities on this site are the line of $p$
in the matrix module, the line of $x\otimes x$ in the symmetric square for a vector
$x$ spanning $p$, and its conjugate. Since the real span of the probes contains the
identity, every constituent other than these three types is absent.

\emph{Excluding the symmetric square.}
Project the probe output for an arbitrary complexified input onto a putative
symmetric square on the active site and any fixed coefficient of its multiplicity
space. We can identify this output with a complex symmetric matrix $U$ in the
original basis. It lies in the line of $xx^{\mathsf T}$.

For $d\ge3$ a right eigenvector of the weighted shift for the eigenvalue $\lambda$
is $x=(\lambda^{d-1},\lambda^{d-2},\ldots,1)^{\mathsf T}$. This spans the range of
$M_\lambda$. Hence
\[
               U_{00}=\lambda^{2d-2} U_{d-1,d-1}.
\]
Both sides are polynomials in $\lambda,\bar\lambda$. The coefficient of
$\lambda^{d-1}\bar\lambda^{d-1}$ on the right is zero. On the left it is the chosen
$00$ coordinate of the original input by the identity coefficient in
Theorem~\ref{thm:cycle}. This contradicts the presence of a full symmetric
square.

For $d=2$ write
\[
 M_z=\alpha(z)I+\beta(z)X+\gamma(z)Z,\qquad
 \beta=-\mathrm i(1-z^2),\qquad \gamma=2\mathrm i\delta z .
\]
This symmetric rank-one matrix itself spans the line of $xx^{\mathsf T}$. With
$h=(1,z,z^2,\alpha(z))$ we have $U=\sum_b U_b(z)\overline{h_b(z)}$, each entry of
$U_b$ in the complex span of the four holomorphic functions $h_j$. Every $U_b$ is
proportional to $M_z$ pointwise. Indeed the vanishing of all $2\times2$ minors
of the two columns $\operatorname{vec}U,\operatorname{vec}M_z$ gives identities $\sum_b
f_b(z)\overline{h_b(z)}=0$ with holomorphic $f_b$. All mixed Taylor coefficients
vanish. The Taylor vectors of $h$ span $\C^4$, forcing every $f_b$ to vanish.

Write $U_b=u_0 I+u_1 X+u_2 Z$ with $u_j=a_j(z)+b_j\alpha(z)$, $\deg a_j\le2$, $b_j$
constant. Since $\alpha$ is not rational, the relation $\gamma u_1=\beta u_2$ gives
$\gamma b_1=\beta b_2$, whence $b_1=b_2=0$. Coprimality of $\beta,\gamma$ and
$\deg\beta=2$ give $u_1=c_b\beta$, $u_2=c_b\gamma$ with $c_b$ constant.
Proportionality gives $u_0=c_b\alpha$. Consequently the coefficient of $|\alpha|^2$
in $U$ lies in the line of $I$. The products $h_j\overline{h_b}$ are independent by
the same Taylor argument. As that coefficient must be the original input projected
onto the symmetric square, this is impossible. Complex conjugation excludes the
conjugate symmetric square in both dimensions.

\emph{Recovering the real space.}
Repeating on the other site leaves only copies of the matrix module on both sites.
The resulting product module is the complexification of $P_0$. It is irreducible as
the outer tensor product of the defining modules on the four simple complex
factors. Thus $P_0$ is absolutely irreducible over the reals. Taking the real space
$M$ of intertwining maps from $P_0$ to $V_{AA}$ gives the asserted identification
by evaluation. Indeed the intertwining equations are real linear, and after
complexification evaluation is an isomorphism by the decomposition just proved and
Schur's lemma. The inclusion and projection are intertwiners, so have the displayed
forms with $v(a)=1$.

\emph{The derivative in each extra copy.}
For a real functional $b$ on $M$ with $b(a)=0$ set $C_b=(\id\otimes b)L i$. Take
pure projectors $p,q$ and let $q'$ be a pure projector with $\Tr(q'q)>0$. By
\eqref{eq:highernull} the comparison motion gives a smooth conditional projector
$p(t)$ through $p$. For any smooth projector $r(t)$ onto a line perpendicular to
$p(t)$, the actual product probability on $r(t)\otimes q'$ is $O(t^3)$. This holds
also in the original coordinates, undoing any local transpose on the inputs and
tests.

Let $r=r(y)$ run over projectors in smooth real coordinates near any $r(0)$
perpendicular to $p$. For $X(t)=T_t i(p\otimes q)$ put
\[
 m(t,y)=\Tr[(r(y)\otimes q')\pi X(t)],\qquad
 h(t,y)=\Tr[(r(y)\otimes q')(\id\otimes b)X(t)] .
\]
For any rank-one projector $r$, approximate it by
$g=r+\epsilon(I-r)$ and multiply the lift of
$(\det g)^{-1/d}g$ by $(\det g)^{2/d}$. This is congruence by $g$
on every copy. The limit gives a positive rank-one filter on the
entire pair. Apply these filters at both sites with $r(y),q'$. The filtered state
has mass $m$, and contraction by the two traces and $b$ gives $h$. Thus $|h|\le K_b
m$ for some constant $K_b>0$ by compactness. Both signs of time are allowed by
isolated reversibility.

At the origin the Hessians of $m$ and $K_bm\pm h$ are positive semidefinite since
the functions are nonnegative there and nearby and vanish there. A smooth
perpendicular test through the chosen line exists by rotating a basis along $p(t)$.
Its tangent $(1,\dot y)$ is null for the Hessian of $m$ by the order-three bound,
and hence for both other Hessians. Thus the Hessian of $h$ kills this vector. Since
$h(0,y)=0$ identically, its pure test block vanishes. The test components of the
Hessian applied to $(1,\dot y)$ thus give the vanishing of all
mixed time and test derivatives. Also $\partial_t h(0,0)=0$ by the same bound with
$y=0$ and the minimum of $m$.

It follows that contraction of $C_b(p\otimes q)$ against $q'$ on the second site
has zero expectation and zero first test derivatives on every line perpendicular to
$p$. The expectations kill the complementary block and the derivatives towards the
line of $p$ kill the two cross blocks. Only a multiple of $p$ remains. Varying $q'$
over a spanning open set of pure projectors and exchanging the two sites shows that
$C_b(p\otimes q)$ lies in the line of $p\otimes q$. These projectors form a
connected spanning family. The eigenvalue is the trace of the output on each
normalized projector. Thus it varies continuously in a finite set and must be
constant, so $C_b$ is scalar. For a basis $(b_j)$ of the annihilator of
$a$, write $C_{b_j}=c_j\id$. Since $v(a)=1$, there is a unique
$c\in\ker v$ with $b_j(c)=c_j$. The rows $v,b_j$ form a basis
of $M^*$, so $\pi L i=A_0$ gives the asserted formula.
\end{proof}

\begin{corollary}[A sharp dimension gap for transfer]\label{cor:gap}
In Theorem~\ref{thm:global}, under saturation and the three-wire condition,
\begin{equation}\label{eq:gap}
 C\ne0\quad\Longrightarrow\quad
       \dim V_{AA}\ge 3(\dim V_A)^2 .
\end{equation}
The factor three is attained. Consequently $\dim V_{AA}<3(\dim V_A)^2$ can replace
stationarity in the preparation version.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:copies} and let $Y$ be the average of $L$ under conjugation
by the lifted local special unitary groups. The average belongs to the Lie algebra
of the compact pair base automorphism group. It preserves the common fixed subspace
$(I\otimes I)\otimes M$. On that subspace the mass is a nonzero multiple of $v$.
The commutator form gives $A_0(\omega\otimes\omega)=0$ in
either orientation. Since $\theta$ is fixed by the local groups and
\[
                  L\theta=(I/d\otimes I/d)\otimes c
\]
is fixed as well, $Y\theta=L\theta$. If $\dim M\le2$, the restriction of $Y$ to the
fixed subspace is skew in an invariant metric and has a nonzero left null vector.
Such a generator vanishes in dimension at most two. This gives $c=0$, hence $C=0$.
Otherwise $\dim M\ge3$, giving \eqref{eq:gap}. Proposition~\ref{prop:disk}
realizes $\dim M=3$ with $c\ne0$ and spans by preparations at every width.
\end{proof}

The bound requires nonzero transfer from independent inputs.
Proposition~\ref{prop:matching} has two matrix copies on its pair,
with $C=0$ and $B\ne0$.

\subsection{What the additional matrix copies represent}

The space $M$ in Theorem~\ref{thm:copies} can be given an operational
meaning by fixing two pure marginals. Work throughout this subsection
under the three-wire condition at saturation, with the isolated contact
and slope hypotheses. For rank-one projectors $p,q$ put
\[
 M_+=\{m\in M:p\otimes q\otimes m\in C_{AA}\},\qquad
 \mathcal B=\{m\in M_+:v(m)=1\}.
\]
Call a point of $\mathcal B$ a record. The definition is independent of
$p,q$ by the two lifted unitary actions. The set $\mathcal B$ is compact
by its embedding in the pair base and contains $a$. It spans $M$.
Indeed the two rank-one filters constructed in Theorem~\ref{thm:copies}
map the pair space onto $p\otimes q\otimes M$ and take positive vectors
to positive vectors. Their images of a spanning set therefore give the
assertion after normalization of the nonzero outputs.

\begin{corollary}[Motion of a record invisible to the contact]\label{cor:decouple}
If $B=0$, as holds for an interior blank, there is a linear map $D_M$
with $vD_M=0$ such that
\[
 T_t=e^{tA_0}\otimes e^{tD_M},\qquad e^{tD_M}\mathcal B=\mathcal B
 \quad(t\in\R)
\]
on the isolated pair, using the mathematical inverse at negative times.
\end{corollary}
\begin{proof}
For any $m\in\mathcal B$, the condition $B=0$ gives
$\pi T_t(X\otimes m)=e^{tA_0}X$. In particular, starting from
$p\otimes q\otimes m$, the probability of the moving perpendicular
test in the proof of Theorem~\ref{thm:copies} is identically zero.
The same argument with $m$ in place of $a$ applies. The filtered mass
still bounds each filtered coordinate, and the initial contraction
by any $b$ with $b(m)=0$ still vanishes. Thus
$X\mapsto(\id\otimes b)L(X\otimes m)$ is scalar for each such $b$.
Contraction with $v$ gives $A_0X$. Taking a basis of normalized
records defines a linear $D_M$ by
\[
 L(X\otimes m)=A_0X\otimes m+X\otimes D_Mm,\qquad vD_Mm=0.
\]
The two summands of the generator commute, proving the factorization.
Filtering the evolved state back to $p,q$ gives $e^{tD_M}m$ times
the survival probability of the initial product line. This probability
is one at zero and independent of $m$, so it stays positive on a common
interval around zero. Iterating gives preservation of $\mathcal B$ in
both directions for all times.
\end{proof}

This factorization holds for the chosen motion. The cone itself need
not have been given as a tensor product with a separate record system.

\begin{corollary}[A centering test with two pure marginals]\label{cor:neutral}
For a single pair of pure local states $p,q$, suppose $i(p\otimes q)$
is the centroid of all joint states with these two marginals, using
volume in their affine hull and the singleton convention. Then the
blank $\theta$ is stationary and interior. Either preparation spanning
or readout separation now suffices for the composition conclusion
of Theorem~\ref{thm:global}. If $i(p\otimes q)$ is also pure, then
$\dim V_{AA}=(\dim V_A)^2$ without either assumption.
\end{corollary}
\begin{proof}
For the specified marginals, conditioning on the second site refines
the pure first state into proportional substates. Thus the visible
projection is $p\otimes q$. Filter the first site by $I-p+\epsilon p$.
The mass is $\epsilon^2$, so each matrix copy has norm $O(\epsilon^2)$.
Congruence on that site scales the complementary block by one and
the cross blocks by $\epsilon$, forcing them to vanish before filtering.
Doing the same on the second site shows that the whole set in question
is $p\otimes q\otimes\mathcal B$. This uses no assumption on $B$.
Consequently $a$ is the centroid of $\mathcal B$ and is interior in $M_+$.

The normalized states fixed by both local unitary groups are exactly
$\omega\otimes\omega\otimes\mathcal B$. One inclusion follows by averaging
the pure lines, the other by filtering a fixed state onto them. The
averaged generator $Y$ from Corollary~\ref{cor:gap} commutes with
both local actions. Its flow preserves this fixed base and hence fixes
its centroid $\theta$. Thus $L\theta=Y\theta=0$. A positive row vanishing
at $\theta$ vanishes at $p'\otimes q'\otimes a$ for all pure $p',q'$ by
averaging over the two rotations. Interiority of $a$ forces it to vanish
there for all records, which span. Hence the row is zero and $\theta$
is interior. Finally, a relative interior point can be extreme only
in a singleton. Purity therefore gives $\dim M=1$.
\end{proof}

\Needspace{9\baselineskip}
\begin{corollary}[A sharp dimension gap for transfer in both directions]\label{cor:double}
Under the hypotheses of Theorem~\ref{thm:copies},
\[
 B\ne0,\quad C\ne0\quad\Longrightarrow\quad
                 \dim V_{AA}\ge 4(\dim V_A)^2 .
\]
The factor four is attained. The condition concerns the two blocks
separately and allows $BC=0$.
\end{corollary}
\begin{proof}
Suppose $C\ne0$. By Corollary~\ref{cor:gap} it suffices to prove
$B=0$ when $\dim M=3$, since $\dim M$ is integral. Let $G$ be the group of lifted local special
unitaries and $Y$ the average of $L$ under conjugation by $G$.
For any pure product row $r$, the two rank-one filters give
$(r\otimes\id)C_{AA}\subset M_+$. For a pure product projector
$x=p\otimes q$ and $m\in\mathcal B$, each matrix component of
$Y(x\otimes m)$ is diagonal in a product basis adapted to $p,q$,
by invariance under the local diagonal unitaries in that basis.
For every other basis line with row $r$, the curve
$(r\otimes\id)e^{tY}(x\otimes m)$ lies in $M_+$ and starts at zero.
Its two-sided derivative vanishes since $M_+$ is pointed.
Thus $Y(x\otimes m)\in x\otimes M$. Transitivity of $G$ on these
projectors, commutation with $G$ and spanning give $Y=\id\otimes D$.
Its flow preserves the record base and is nontrivial since
$Y\theta=L\theta\ne0$.
On the affine plane of $\mathcal B$ choose its centroid as origin and
an invariant Euclidean metric by compactness. The flow gives all plane
rotations, so the compact convex base is a disk. Scaling its radius to
one gives coordinates $(s,z)\in\R\oplus\R^2$ with $v(s,z)=s$ and
$\mathcal B=\{(1,z):\|z\|\le1\}$.

Write any generator $Z$ of pair base automorphisms in blocks $Z_{ij}$
on $P_0$ indexed by the record basis $e_0,e_1,e_2$. We claim
\[
                Z_{00}=Z_{ii},\qquad Z_{0i}=Z_{i0}\qquad(i=1,2).
\]
Indeed, by the same filters, for either sign the function
\[
 (r\otimes(e_0^*\mp e_i^*))e^{tZ}
                 \bigl(x\otimes(e_0\pm e_i)\bigr)
\]
is nonnegative and vanishes at zero. Taking its derivative for both
signs and varying $r,x$ gives the claim.

Subtract from $L$ its conjugate by a half-turn of the disk and divide
by two. Writing $H_i=L_{0i}$, the resulting generator has the form
\[
 N(H_1,H_2)=
 \begin{pmatrix}
 0&H_1&H_2\\ H_1&0&0\\ H_2&0&0
 \end{pmatrix}.
\]
For $g\in G$ write $H_{i,g}=gH_i g^{-1}$ using its action on $P_0$.
The commutator $[N,gNg^{-1}]$ is itself a generator in the
pair Lie algebra. Its diagonal blocks are $[H_1,H_{1,g}]+[H_2,H_{2,g}]$,
$[H_1,H_{1,g}]$ and $[H_2,H_{2,g}]$. They must agree, so both
commutators vanish. Along any smooth path in $G$, with $X=\dot g g^{-1}$,
\[
 \frac{d}{dt}\Tr(H_i H_{i,g})=\Tr(H_i[X,H_{i,g}])
                        =\Tr([H_{i,g},H_i]X)=0 .
\]
As $G$ is connected, this trace equals $\Tr(H_i^2)$ throughout $G$.
Its average is zero since $Y=\id\otimes D$ has no blocks between
the scalar and plane coordinates. Hence $\Tr(N^2)=2\Tr(H_1^2+H_2^2)=0$.
In an invariant inner product for the compact pair base automorphism
group $N$ is skew, so $N=0$. In particular
$L_{01}=L_{02}=0$, which gives $B=0$.
Proposition~\ref{prop:edge} attains equality with both blocks nonzero.
\end{proof}

\section{From product data to instruments}\label{sec:complete}

The direction of the circuit argument depends on which transfer block
vanishes. We first obtain tensor coordinates without identifying a
transformation on an extension by its isolated action.

\begin{lemma}[Two ways to obtain local tomography]\label{lem:complete}
Either of the following conditions gives local tomography on all types.
\begin{enumerate}
\item $C=0$ and the preparation networks span at unbounded widths.
\item $B=0$ and the readout circuits separate the states at every width.
\end{enumerate}
\end{lemma}
\begin{proof}
If $C=0$, then $Li=iA_0$, so $T_t i=i\exp(tA_0)$. On independent
inputs a contact therefore produces a linear combination of products
on its two wires. With more independent wires the same equality holds
tensored with their preparations, by parallel composition. Thus a
network starting from products stays in the product span. Permutations,
fresh wires, discards and mixtures preserve it. At every tested width
this span is the full space. Padding with fixed states and discarding
them gives the same conclusion at every smaller width.

For $B=0$ the contact descends to local statistics in the sense of
\cite[Lemma~2]{shadow}. Indeed $\pi L=A_0\pi$, so $\pi T_t=\exp(tA_0)\pi$.
A product row pulled back by a contact is a linear combination of
product rows. This equality still holds with any product of outcome
rows on untouched wires. Indeed, conditioning first on those outcomes
leaves a substate of the active pair, where the equality holds.
Follow a readout circuit backwards on each classical branch. A local
event pulls a local row back to another local row, discarding inserts
a unit and a preparation contracts a row to a scalar. Permutations
reorder the rows. Summing branches leaves every readout in the product
row span. Separation now makes this the full dual space.

In either case independent products of local bases and their dual
rows pair as tensor bases, so $V_{A^n}=V^{\otimes n}$. For factors
$X,Y$ of powers, append their respective complements in fixed states
and use the reversible identifications with powers. The two embeddings
have physical left inverses by discarding. Product rows on the powers
pull back to product rows on $XY$, so these separate as well. In these
coordinates every event acts with a spectator by tensoring its
isolated action with the identity, as is seen on product inputs.
\end{proof}

\subsection{Fixing the matrix coordinates on all powers}

\begin{lemma}[The orientation on a chain]\label{lem:chain}
Suppose local tomography holds and the isolated slope and contact
hypotheses hold at $\ell''(0)=0$. In the same matrix coordinates on
every wire, all powers have the usual complex quantum state spaces.
All unitary conjugations on each power are in the channel closure.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:cartan} and Theorems~\ref{thm:real}
and~\ref{thm:higher} give the matrix wire and the two possible
orientations of the pair generator. By Lemma~\ref{lem:collision}
the local slope flows are in channel closure. They generate all local
unitary conjugations in closure. Indeed their Lie algebra consists of
commutators with traceless Hermitians, and the space of these Hamiltonians
is a nonzero invariant subspace of $W$ under all the slopes.
Irreducibility makes it all of $W$. Local tomography permits placing
these limits on any wire.

Use the ordinary tensor coordinates if the pair generator is a
Hamiltonian commutator. In the other case temporarily transpose the
matrix coordinates on every even site of a chain. In both conventions
the adjacent contacts act by unitary conjugations. Transposing the
first site instead of the second differs by a full pair transpose,
which takes a commutator generator to another such generator. Local
unitaries still range over all local conjugations. Every adjacent
Hamiltonian has a nonzero component in $W\otimes W$, since a sum of
local Hamiltonians would give no variation of the marginal slope.

The relevant control arguments concern unitary groups, for which there
is an extensive literature on Lie generation and on two-qubit universality
\cite{js,altafini,childs}. We give the argument used on this chain. For blocks of
Hilbert dimensions $a,b\ge2$ suppose all local unitaries are in closure
and an available Hamiltonian has a nonzero interaction component.
In the closed group of conjugations subtract the local terms at the
Lie algebra level. Conjugating the remainder by the two local groups
spans the tensor product of their traceless Hermitian spaces. Indeed
the two complexified modules are the adjoint modules of
$\mathfrak{sl}_a(\C)$ and $\mathfrak{sl}_b(\C)$, irreducible by
simplicity, and their tensor product is irreducible for the product
group. Together with the local terms these are all traceless
Hamiltonians on the joint block. The group is consequently the whole
projective unitary group. Positive times suffice in closure by compact
recurrence. Starting with two sites and adjoining one site at a time
proves the assertion on every chain, since the last edge still has a
nonzero interaction across the new cut.

In the chosen coordinates the state cone contains every product of
rank-one projectors. Unitary invariance and convexity give all positive
semidefinite matrices. Conversely, by Lemma~\ref{lem:effect} each
local rank-one test is a limit of rescaled outcomes. Their products
are therefore nonnegative on the entire state cone, also in the
temporarily transposed coordinates. Unitary invariance gives every
rank-one test, proving the reverse inclusion.

The alternating convention is impossible on three sites. In that
convention physical exchange of sites one and two acts as matrix
interchange followed by transposition on both of those sites.
Apply it to a maximally entangled projector on sites one and three
times a pure state on site two. The resulting matrix contains the
partial transpose of the entangled projector on sites two and three.
This is the Hilbert-space swap divided by the local dimension and
has a negative eigenvalue on the antisymmetric space. Positivity of
exchange rules this out.
\end{proof}

\subsection{Exact gates and fixed outcome probabilities}

\begin{lemma}[Positive-time words]\label{lem:words}
If a dense subsemigroup of $\mathrm{PU}(N)$, $N\ge2$, contains
$\exp(tX)$ for $t\ge0$ and some nonzero $X\in\mathfrak{pu}(N)$,
it is the whole group.
\end{lemma}
\begin{proof}
We use the open-set argument for exact universality
\cite{harrow}, keeping the variable times strictly positive.
The adjoint orbit of $X$ spans the Lie algebra by simplicity. Write
$m=N^2-1$. In the word
\[
     g_1\exp(t_1 X)\cdots g_m\exp(t_m X)
\]
choose the fixed $g_j$ in the semigroup successively. At $t_j=1$
for all $j$, the derivative in variable $t_j$, translated back on
the right, is the conjugate of $X$ by the prefix ending in $g_j$.
At each step these prefixes range over a dense set, so the next
column can be chosen outside the span of the preceding columns.
The inverse function theorem yields an open set $O$ in the semigroup
using only positive times. For each $g$ in the group, density gives
a semigroup element in $gO^{-1}$, proving the claim.
\end{proof}

\begin{lemma}[Two sufficient controls]\label{lem:exact}
In the situation of Lemma~\ref{lem:chain}, all unitary conjugations
on powers are actual under either of the following conditions.
\begin{enumerate}
\item The pair satisfies \eqref{eq:control}.
\item The full returns \eqref{eq:bias} hold with $D,E$ jointly
irreducible on $W$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first case take the closure of words in the pair contact and
interchange. This compact group has nonzero Lie algebra by the
variation of the slope. Identifying its Lie algebra with traceless
Hamiltonians gives a subspace invariant under the contact and
interchange, hence under their infinitesimal contact generator and
interchange. By \eqref{eq:control} this is the entire traceless
space. Thus the words are dense on the pair, and Lemma~\ref{lem:words}
gives every pair conjugation exactly. Appending and discarding a wire
gives the local conjugations as well.

In the second case exponentiating \eqref{eq:bias} and discarding the
returned setting gives the actual one-wire channels $e^{tD},e^{tE}$ for
$t\ge0$. The same Lie algebra argument with $D,E$ gives density on
one wire. At least one flow is nonconstant, so Lemma~\ref{lem:words}
gives all local conjugations. In both cases actual local conjugations
and positive-time contacts on adjacent sites generate a dense semigroup
on each larger power by the chain argument. It contains a nonconstant
flow, so another application of Lemma~\ref{lem:words} gives equality.
\end{proof}

\begin{lemma}[Factors and instruments]\label{lem:flags}
Under Lemma~\ref{lem:chain} the matrix coordinates extend compatibly
to every type. All finite quantum instruments are in operational
closure. If all unitary conjugations on powers are actual, all these
instruments are actual.
\end{lemma}
\begin{proof}
Every event between powers is completely positive. Its action on a
maximally entangled input with an untouched copy gives a positive Choi
matrix by local tomography. Explicitly, decomposing this matrix into
outer products and reshaping the vectors gives a Kraus representation.

For each type $X$ choose a reversible identification of $X$ and its
complement together with a power. Let $j_X$ append a pure complement
and use this identification, and let $r_X$ undo it and discard the
complement. Then $r_Xj_X=I$. The image of the normalized base is the
face with the specified pure marginal. Indeed conditioning on the other
factor can only refine this marginal into proportional substates, and
product rows separate. A face of a matrix base consists of all states
supported on one subspace. Take a relative interior point of the face,
whose support contains all the others, and use that it dominates a
positive multiple of each state on its support. Choose coordinates on
that subspace for $X$.

The embedding $j_X\otimes j_Y$ realizes the full matrix base on the
tensor product of the two supports. Its linear image is the full
Hermitian space there by product spanning, and the channel
$(j_Xr_X)\otimes(j_Yr_Y)$ fixes that image pointwise. Thus every
density matrix there is recovered by $r_X\otimes r_Y$. Comparing this
embedding with $j_{XY}$ gives mutually inverse completely positive
channels on the two supports, since each comparison is a restriction
of an encoding after a decoding between powers. Such channels are
unitary changes of basis. Indeed the dimensions agree, and for Kraus
families $(A_i),(B_j)$ every $B_jA_i$ is scalar by the rank-one Choi
matrix of the identity. Some product is nonzero, so all $A_i$ are
proportional and trace preservation gives the assertion. This proves
compatibility. Encoding outputs and decoding inputs proves complete
positivity of all events in the same coordinates.

For clarity, if $V_X^{\rm enc}$ is the Hilbert-space isometry onto the
chosen support, the coordinate map for $r_X$ on the whole power is
\[
  R\longmapsto (V_X^{\rm enc})^*(j_Xr_X)(R)V_X^{\rm enc}.
\]
It is completely positive because $j_Xr_X$ acts between powers.
Thus this decoding does not presuppose a result about arbitrary
instruments between the smaller types.

It suffices to implement instruments between powers. Indeed extend
a prescribed instrument between supports by first decoding and finally
encoding, then use the actual input encoding and output decoding
around the implementation. For the dilation, a perfectly distinguishable
pair can be encoded on a power, with its test pulled back by decoding.
The binary effect has eigenvalues one and zero. Pure eigenstates for
these values and their products give arbitrarily many mutually
orthogonal, perfectly readable flags $f_{ia}$. For the corresponding
joint flag effects $F_b$ and codewords $f_c$, $0\le F_b\le I$ and
perfect discrimination give $F_b f_c=\delta_{bc} f_c$. In particular
$\langle f_{c'},F_b f_c\rangle=\delta_{bc}\delta_{c'c}$. This removes
all cross terms between distinct Kraus labels, even when several
labels contribute to the same recorded outcome. For target Kraus maps
$K_{ia}$ with outcome $i$ and Kraus index $a$, the map
\[
       \psi\longmapsto\sum_{i,a} K_{ia}\psi\otimes f_{ia}
\]
is an isometry by normalization. Append fixed pure blanks on input
and output to reach the same width, extend the isometry on the input
subspace to a unitary, read the flags, forget $a$ and discard extra
wires. This realizes all branches in one test. If the unitary is only
in closure, approximating just this unitary gives convergence of every
branch at its prescribed weight. Finally every density matrix has an
actual purification on a copy, by taking the projector on
$\sum_j\sqrt{p_j}\,|j\rangle\otimes|j\rangle$ in an eigenbasis with
eigenvalues $p_j$. All states of the identified bases are available.
\end{proof}

\subsection{Contacts in ordinary quantum theory}\label{sec:converse}

In full quantum theory independent preparations span and independent
tests separate. The blank $I/d\otimes I/d$ is stationary and interior
for every Hamiltonian contact. The table has $\ell(t)=0$ since the
contact acts orthogonally on all Hermitians. We give separate choices
of Hamiltonian for the two control hypotheses.

\paragraph{Two returned settings.}
Let $P$ be the diagonal matrix with entries $2^j$, $0\le j<d$,
minus its mean times the identity. Let $Q$ have zeros on the diagonal
and ones elsewhere. Use the contact given by conjugation with
\begin{equation}\label{eq:ham}
             U_t=\exp(-\mathrm i tP\otimes Q).
\end{equation}
Take $\eta$ and $\zeta$ to be eigenprojectors of rank one for nonzero
eigenvalues of $Q$ and $P$, respectively. They give the full returns
with local generators nonzero multiples of $-\mathrm i [P,\cdot]$ and
$-\mathrm i [Q,\cdot]$. All directed nonzero gaps of $P$ are distinct, since
the largest power of two dividing a positive gap is the smaller
of the two powers. In the complexified Lie algebra generated by $\mathrm i P,\mathrm i Q$,
polynomials in the commutator with $P$ applied to $Q$ therefore isolate
every off-diagonal matrix unit. Brackets give the traceless diagonals.
This proves generation of $\mathfrak{su}(d)$ and irreducibility on $W$.
The maximally mixed second setting gives zero first slope, so any
$x$ with $[P,x]\ne0$ gives \eqref{eq:feed}.

\paragraph{Irreducibility on the pair.}
Let $S$ denote Hilbert-space interchange on the pair, with matrix
$\operatorname{diag}(I_a,-I_b)$ in an orthonormal eigenbasis.
Both $a,b$ are positive. In this basis rotate by
\[
   O=\exp\!\left(\delta
       \begin{pmatrix}0&J\\-J^{\mathsf T}&0\end{pmatrix}\right),
       \qquad J\in\R^{a\times b}\ \text{with all entries one}.
\]
For small $\delta>0$ every entry of $S'=O^{\mathsf T}SO$ is nonzero.
The cross block starts with $2\delta J$, and the diagonal blocks
have second-order terms $-2\delta^2 JJ^{\mathsf T}$ and
$2\delta^2 J^{\mathsf T}J$. Set
$D_c=\operatorname{diag}(c^j)_{j=0}^{d^2-1}$ and $H=OD_c O^{\mathsf T}$.
Choose an integer $c\ge2$ such that every off-diagonal entry of
$S'D_cS'$ is nonzero. Each is a nonzero polynomial in $c$, excluding
only finitely many choices. The gaps of $D_c$ are distinct by the same
divisibility argument. The matrix-unit calculation just used shows
that $\mathrm i H,\mathrm i SHS$ generate all traceless skew matrices modulo scalars.

This generation persists for $H_\epsilon=H+\epsilon S$ at small
$\epsilon$, since finitely many Lie words witness full rank. Choose
such an $\epsilon$ making
\[
          p\longmapsto\Tr_2[H_\epsilon(I\otimes p)]
\]
invertible on Hermitians. Its determinant polynomial has leading
coefficient one because $S$ gives the identity map. The contact with
unitary $\exp(-\mathrm i tH_\epsilon)$ now has first marginal slopes spanning
all commutator directions, since normalized settings span the
Hermitians. In particular the slopes vary. A subspace of pair
differences invariant under its generator and interchange is invariant
under the commutators with both $H_\epsilon$ and $SH_\epsilon S$.
Simplicity gives \eqref{eq:control}.

\begin{proposition}[A limit of gates need not be an actual gate]\label{prop:actual}
At saturation all three sufficient sets of assumptions for tomography
in Theorem~\ref{thm:global} can hold while a unitary channel is unavailable.
\end{proposition}
\begin{proof}
Use full quantum state bases on qubit powers, all preparations,
partial exchanges $\exp(-\mathrm i tS)$, permutations, discards, destructive
computational measurements and finite classical control and mixtures.
The marginal slopes $D_p x=-\mathrm i [p,x]$ follow by partial trace. They vary
and give all local rotations in closure by repeated weak contacts.
Consequently local measurements in arbitrary bases can be approximated.
For distinct states a strict difference in a product probability
persists under a sufficiently close approximation, proving readout
separation. Independent preparations span. The blank and curvature
conditions hold as above, while the contact commutes with interchange
and preserves the proper space of total observables
$F\otimes I+I\otimes F$ with $\Tr F=0$.

Suppose a finite circuit implements the Hadamard conjugation. Supply
all its preparations, including those needed only on particular
branches, in a finite bank at the start and discard unused registers.
The remaining processor is covariant under the same phase
$Z_s=\operatorname{diag}(1,e^{\mathrm i s})$ on every qubit, also for classical
outcomes. Rotating the bank would thus program all conjugations by
$Z_s H_{\rm Had}Z_s^*$, infinitely many distinct channels.

For completeness, the orthogonality argument of \cite{nc} applies
to this deterministic processor. Each mixed program for a unitary
can be replaced by a pure component by extremality of its rank-one
Choi matrix among channels. Dilate the processor mathematically to
an isometry by retaining its Kraus index. On a pure program for $U$
it sends $\psi$ to $U\psi\otimes e_U$, where purity of the output
and linearity on superpositions make $e_U$ independent of $\psi$.
For two programs the overlap times $I$ therefore equals
$\langle e_U,e_V\rangle U^*V$. Distinct conjugations force orthogonal
programs, impossible in the finite bank.
\end{proof}

\subsection{Proofs of the reconstruction statements}

\begin{proof}[Proof of Theorem~\ref{thm:global}]
By Lemmas~\ref{lem:effect} and~\ref{lem:cartan}, $A_0$ is in
the tensor product of two local cone Lie algebras on a simple Jordan
cone. The trace row kills each derivation and identifies the space
of Jordan multiplications with the dual. Thus $(u\otimes u)A_0=0$
removes the multiplication--multiplication component. All remaining
terms have a traceless derivation on at least one site, giving
$\ell'(0)=\Tr A_0=0$. Theorems~\ref{thm:real} and~\ref{thm:higher}
give the curvature sign, the matrix wire at equality and the
Hamiltonian form using the isolated assumptions alone.

With the spectator, Theorem~\ref{thm:cycle} and
Corollaries~\ref{cor:gap} and~\ref{cor:double} give the transfer
alternative and both sharp bounds.
For preparation spanning, stationarity or the strict dimension bound
makes $C=0$. For readout separation, interiority makes $B=0$.
In the third case $\dim V_{AA}<4(\dim V_A)^2$ ensures that at
least one of $C,B$ vanishes. Since both laboratory assumptions hold,
Lemma~\ref{lem:complete} applies whichever block vanishes. Thus all
three criteria imply local tomography.
Lemmas~\ref{lem:chain} and~\ref{lem:flags} give the matrix
coordinates, purifications and instruments in closure.
Lemma~\ref{lem:exact} gives actual implementation under
\eqref{eq:control}. The second construction in
Section~\ref{sec:converse} gives the converse, and
Proposition~\ref{prop:actual} proves the qualification about closure.
\end{proof}

\begin{corollary}[The two conditions on the blank]\label{cor:stationary}
Assume the isolated contact, both slope hypotheses of \eqref{eq:slopes},
$\ell''(0)=0$ and the three-wire condition. Stationarity
of the independent blank is equivalent to invariance of the product
span. With preparation spanning it is also equivalent to local
tomography. With readout separation, interiority of the independent
blank is equivalent to local tomography.
\end{corollary}
\begin{proof}
Invariance means $C=0$ and gives stationarity since the visible
generator kills $I\otimes I$. The converse follows from
Theorem~\ref{thm:cycle}. The two sufficiency statements follow from
Theorem~\ref{thm:global}. Local tomography gives invariance and
interiority. Indeed a positive row vanishing on the independent blank
vanishes on all products by applying local interiority successively
at the two sites, hence on their span.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:field}]
By marginalization of the visible returns, $D,E$ belong to the family
of marginal slopes. Their irreducibility and \eqref{eq:feed} give
the slope hypotheses. Thus the isolated part of Theorem~\ref{thm:global}
applies even with just the visible returns. With the three-wire
assumption either full return puts a nonzero vector in $\ker C$, so
Theorem~\ref{thm:cycle} gives $C=0$. Hence $T_t i=i\exp(tA_0)$
and $\ell(t)=0$ at every time by the traceless generator.
Preparation spanning now gives local tomography by
Lemma~\ref{lem:complete}. Lemmas~\ref{lem:chain},
\ref{lem:exact} and~\ref{lem:flags} give the full conclusion.
The contact \eqref{eq:ham} proves the converse.
\end{proof}

\begin{corollary}[Readout with returned settings]\label{cor:fieldread}
In Theorem~\ref{thm:field} one may replace preparation spanning by
interiority of the independent blank and readout separation.
All finite instruments are still actual.
\end{corollary}
\begin{proof}
Interiority gives $B=0$ by Theorem~\ref{thm:cycle}, so
Lemma~\ref{lem:complete} gives local tomography. Independent
preparations then already span. The same converse applies.
\end{proof}

\section{What the product tests can miss}\label{sec:examples}

The two blocks $B$ and $C$ describe different limitations of a laboratory.
One concerns the states its sources can supply, the other the distinctions
its detectors can read. We give examples with each block separately
nonzero and then with both nonzero. A final example changes the continuity
assumption on three wires. The table lists real pair dimensions.
All four examples have $n=4$ and $\ell''(0)=0$.

\begin{center}
\small
\begin{tabular}{@{}lccccc@{}}
\toprule
Model & $\dim V_{AA}$ & $B$ & $C$ & Spanning & Readout\\
\midrule
Rotating disk (Prop.~\ref{prop:disk}) & 48 & zero & injective & yes & no\\
Matching (Prop.~\ref{prop:matching}) & 32 & nonzero & zero & no & yes\\
Edge qubit (Prop.~\ref{prop:edge}) & 64 & nonzero & injective & yes & yes\\
Discontinuous placement (Thm.~\ref{thm:boundary}) & 17 & zero & rank one & yes & no\\
\bottomrule
\end{tabular}
\end{center}

All four theories have only the finite powers of one qubit wire as types.
Zero wires give the real scalars. We use the Pauli matrices $X,Y,Z$ and set
\[
 \omega=I/2,\qquad \eta=(I+X)/2,\qquad \zeta=(I+Z)/2,\qquad
 U_t=\exp(-\mathrm i t Z\otimes X),\qquad \mathcal U_t(R)=U_t R U_t^* .
\]
In every example $A_0=\pi Li$ acts by $A_0R=-\mathrm i [Z\otimes X,R]$.
Consequently the visible returns \eqref{eq:visiblebias} have
$Dv=-\mathrm i [Z,v]$ and $Ev=-\mathrm i [X,v]$. These generate rotations about two
perpendicular axes on the Bloch ball and act irreducibly on the real
space of differences. The first marginal slope for setting $\omega$
vanishes, so $x=X$ verifies \eqref{eq:feed}. None of these four
contacts satisfies the extra control hypothesis \eqref{eq:control}.
The line spanned by $Y\otimes Y$ is invariant under both $A_0$
and interchange.

In each construction allow all states of the indicated normalized base
as preparations. Close the specified operations under finite circuits,
randomization, conditioning and coarse-graining. Identify events by
their statistics on all extensions. The rules below specify the action
with untouched wires as well as on isolated inputs. In each case summing
the outcomes of a destructive test gives discard. The stated unit is
therefore deterministic and is unique by spanning. The computational
basis on one wire supplies a perfectly distinguishable pair.
For disjoint blocks, parallel composition on an arbitrary extension is
defined by applying the two corresponding placements in succession.
Commutation of disjoint operations makes the order immaterial. Equality
on all extensions permits replacing either operation while the other
block is a spectator to it. Thus composition descends to operational
equivalence classes and is bilinear on their spans.

\subsection{A rotating record created by contact}\label{sec:disk}

\begin{proposition}[Visible returns and an interior blank do not imply stationarity]\label{prop:disk}
The bound in Corollary~\ref{cor:gap} is attained with continuous
reversible placements at every width, the visible returns, irreducible
returned slopes, a nonzero marginal response and $\ell(t)=0$ for all
$t$. Preparation spanning holds at every width. The independent blank
is interior, yet $L\theta\ne0$ and $C\ne0$. Here $B=0$.
\end{proposition}
\begin{proof}
Use the pairwise assignment of extra factors in \cite{latent} with
a change of state space and of the rule for independent inputs.
Give each unordered pair of wires a disk with normalized base, reference
state and unit
\[
 \mathcal D=\{(1,x,y):x^2+y^2\le1\},\qquad
 a=(1,c,0),\quad 0<c<1,\qquad v(s,x,y)=s.
\]
On $n$ wires take the convex hull in the real tensor product of
\[
 \rho\otimes\bigotimes_e a_e,\qquad
 \rho\ge0,\quad\Tr\rho=1,\quad a_e\in\mathcal D ,
\]
where $\rho$ is an arbitrary $n$-qubit density matrix and $e$ ranges
over the unordered pairs. The unit is trace times all disk units.
Independent preparation tensors the quantum data, retains the internal
disks and inserts $a$ on every pair across the cut. This is associative
since each new pair gets the same state. Permutations relabel all factors.
Discarding wires traces their qubits and applies $v$ to all incident disks.

On an ordered pair apply $\mathcal U_t$ to its qubits and rotate the last
two coordinates of its common disk through $t$, leaving all other factors
untouched. This is a periodic group of base automorphisms at every width.
Allow destructive tests on any block by an ordinary quantum measurement
and separate measurements on its internal disks. The binary disk tests
with rows $(s\pm x)/2$ and $(s\pm y)/2$ suffice. Contract the measured
factors with the chosen outcomes and discard disks crossing to surviving
wires. Positivity follows on the displayed generators. These tests
separate states by tensor spanning.

Operations on disjoint blocks commute. An edge between the blocks is
carried along, discarded if an endpoint is removed, or initialized
independently if an endpoint is new. Neither operation tests this edge.
The rules also respect independent preparations. At fixed input and
output ports, each circuit branch specifies a partial injection from
surviving input wires to outputs. It determines the entire action on
disks crossing to any spectator. Group the internal branch maps by this
injection and add within each group. The resulting finite list of linear
maps determines the action on every extension, so the process span is
finite dimensional.

On a pair $i(R)=R\otimes a$ and $\pi=\id\otimes v$. The blank
$\theta=(I/4)\otimes a$ is interior. Choose full-dimensional simplices
inside the normalized matrix and disk bases with $I/4$ and $a$ in
their respective interiors. Products of their vertices form a linear
basis in which $\theta$ has strictly positive coordinates. We have
\[
 \pi T_t=\mathcal U_t\pi,\qquad
 Li(R)-iA_0R=R\otimes(0,0,c).
\]
Thus $B=0$, and the product table has constant absolute determinant.
The second equality gives an injective $C$, including nonzero transfer
on the blank, and prevents either full return. The pair dimension is
$16\cdot 3=3(\dim V_A)^2$.

For preparation spanning, contact every pair once in a fixed order,
choosing its time independently from $0,\pi/2,\pi$. With these
choices fixed, the initial product matrices span the entire quantum
space and undergo one fixed invertible conjugation. The final disk
tensor is independent of those matrices. The three rotated copies of
$a$ form a basis of $\R^3$, so varying the choices spans the entire
space. Conversely contacts never transfer disk data to the qubits.
Even a circuit implementing a one-wire event cannot inspect a disk
crossing to a spectator. A circuit using only the devices of the
readout assumption therefore cannot distinguish two states differing
only on a disk.
\end{proof}

\subsection{Readable records outside the face of independent preparations}\label{sec:matching}

\begin{proposition}[Local readout without a spanning source]\label{prop:matching}
With continuous reversible placements, the full returns
\eqref{eq:bias}, irreducible returned slopes, a nonzero marginal
response and $\ell(t)=0$, one can have $C=0$ and $B\ne0$.
The product blank is stationary and lies on the boundary.
Readout holds at every width, while preparation spanning fails at
every width greater than one.
\end{proposition}
\begin{proof}
A matching $J$ is a set of disjoint unordered pairs of wires. On $n$
wires take one copy of the $n$-qubit matrix space per matching. States
are lists $(\rho_J)_J$ of positive matrices of total trace one.
Independent products tensor the matrices and take the union of the
matchings, without adding edges across the cut. Discard traces the
removed qubits, deletes their incident edges and sums matrices with
the same surviving matching. Permutations relabel both data and edges.
Allow ordinary one-qubit instruments, acting identically in every
block and preserving the labels on retained wires. A destructive
readout deletes incident edges as for discard.

On an ordered pair with underlying edge $e$, conjugate the qubits by
$U_t$ when $e\notin J$ and by $I$ when $e\in J$, leaving the label
unchanged. This is a periodic reversible motion at every width. The
rules are positive on each block and respect independent products.
Disjoint operations commute since deleting incident edges cannot change
the status of an edge internal to the other block. The partial injection
argument in Proposition~\ref{prop:disk} applies here too. An input
edge to a spectator is carried along exactly when its local endpoint
survives. New wires have no marks to spectators. For each injection
record the linear maps between the finitely many internal matching
blocks. Their extensions act by the identity on the spectator qubits,
with the indicated update of crossing edges.

To read the state, first swap the quantum data of each original wire
with those of a separate fresh wire, keeping every mark in place.
The edge to a fresh wire is unmarked. On such an edge a contact at
$\pi/4$ and local phases implement the controlled bit flip
\[
 \exp\!\big(-\mathrm i (\pi/4)(I-Z)\otimes(I-X)\big),
\]
as is seen by factoring the exponential of the four commuting terms.
Three controlled flips in alternating directions swap the qubit states,
including their correlations, without relabeling the wires. The fresh wires now carry the quantum
data, on which product measurements suffice.

To inspect an edge of the original register, reset its two qubits to
$|0\rangle$ by matrix swaps with new wires. At $\pi/2$ the second
qubit flips exactly when the edge is absent. Swap this qubit onto a
fresh wire and read it there. No original mark is erased. Repeating
for all edges reads the matching. The joint probabilities of this
record and the data measurements separate the subnormalized matrices
$\rho_J$, proving the readout assertion.

On the isolated pair put
$(\rho,h)=(\rho_\varnothing+\rho_{\{e\}},\rho_{\{e\}})$.
Product readout sees $\rho$ and product preparation sets $h=0$. Thus
\[
 (\dot\rho,\dot h)=(A_0\rho-A_0h,0),\qquad
 \pi T_t i=\mathcal U_t .
\]
This proves the block and return claims. The blank $(I/4,0)$ is fixed.
Independent preparations, contacts, permutations and discards stay
in the empty-matching face, which is proper as soon as $n\ge2$.
\end{proof}

\subsection{When both preparation and readout succeed}\label{sec:edge}

\begin{proposition}[Sharpness with both preparation and readout]\label{prop:edge}
The isolated tests and the three-wire condition of
Theorem~\ref{thm:global} can hold together with preparation spanning
and readout at every width, yet local tomography can fail. The visible
returns \eqref{eq:visiblebias} and continuous reversible placements
at every width are possible. Here $\theta$ is neither stationary nor
interior, and $B,C$ are both nonzero.
\end{proposition}
\begin{proof}
Use the latent composition of Erba and Perinotti
\cite[Sec.~II, Eqs.~(2)--(4)]{latent} for the states, product
preparations and product measurements, with two-dimensional
vertex and latent factors. The dimension $64$ already follows from
this construction. We specify the allowed devices and a Hamiltonian
for which both transfers occur at zero curvature, and prove preparation
and readout with those devices alone.

Give each wire a vertex qubit and each unordered pair an edge qubit.
At width $n$ allow all quantum states of the $n+\binom n2$ qubits,
including entangled states. Independent composition inserts
$P_0=(I+Z)/2$ on each edge across the cut. Discard traces all removed
vertices and incident edges. Permutations relabel the qubits. Allow
destructive vertex measurements. On an ordered pair conjugate by
$\exp(-\mathrm i tH)$, with the two vertices first and their edge last, where
$P_1=I-P_0$ and
\[
 H=Z\otimes X\otimes I+Z\otimes Z\otimes P_1+I\otimes I\otimes X .
\]
All other qubits are untouched. Allow the full real-time group. Only
nonnegative times are used below. Independent composition is associative.
Disjoint operations commute even on entangled inputs since they leave
the edges between the blocks untouched or trace them out. The partial
injection argument of Proposition~\ref{prop:disk} gives finite process
spans, with the internal maps tensored by identities on surviving
crossing qubits. We verify separation below.

Here $i(R)=R\otimes P_0$ and $\pi$ traces the edge. Direct expansion gives
\[
 \begin{aligned}
 A_0R&=-\mathrm i [Z\otimes X,R],&
 CR&=R\otimes(-\mathrm i [X,P_0]),\\
 B(R\otimes h)&=-\mathrm i [Z\otimes Z,R]\Tr(P_1h)
                                      &&(\Tr h=0).
 \end{aligned}
\]
Both transfers are nonzero, but $\Tr(P_1[X,P_0])=0$. Thus $BC=0$
and $\ell''(0)=\Tr(BC)=0$. The blank $(I/4)\otimes P_0$ has deficient
rank and nonzero derivative. The pair has dimension $64$ and the
product span has dimension $16$. This attains the bound of
Corollary~\ref{cor:double}.

Collisions with fresh vertices in the two settings, discarded after
each step, supply all local vertex unitaries in closure. In fact the
new edge starts in $P_0$. Tracing out that edge and the fresh vertex
gives a channel with derivative $D\otimes\id$ or $E\otimes\id$, with
the selected old vertex written first.
This calculation holds on entangled old inputs by linearity. Euler
products give both rotations. At each fixed width the closure of
unitary words in these limiting controls and the contact is a compact
group by recurrence. Its elements can be approximated by the allowed
finite networks.

On a triple consisting of two vertices and their edge, work in
Hermitian coordinates for the Lie algebra of this group. Conjugating
$H$ on the second vertex by $Z$ or $X$ changes the sign of just the
first or second term, respectively. Hence the three terms are available
separately in the algebra. Local rotations of the first term give all
two-vertex Pauli products, so together with the local terms they
generate all vertex unitaries up to phase. Subtracting the part with
edge identity from the second term gives $Z\otimes Z\otimes Z$ up to
scale. All nonidentity two-qubit Pauli strings $Q$ have the same
eigenvalue multiplicities. Vertex conjugations therefore give every
$Q\otimes Z$, and bracketing with the third term gives $Q\otimes Y$.
Brackets of these two families give
$(QQ'+Q'Q)\otimes X$ up to sign. Every two-qubit Pauli string is a
product of two commuting nonidentity strings. For a single active
factor, multiply by the same Pauli twice on the other factor. For the
identity use a square. We thus have all $Q\otimes X$, and brackets
with the same nonidentity $Q$ on both sides give the missing
$I\otimes Y,I\otimes Z$ on the edge. This exhausts the traceless
Hamiltonians on the triple.

For $n\ge2$ these triples give two-qubit unitaries along a connected
graph of all vertex and edge qubits. Swaps route any pair. All longer
Pauli strings follow by induction, bracketing a string of length
$k-1$ with a two-site string that overlaps it on just one active site
with an anticommuting Pauli. The two factors at the overlap can be
chosen to give any desired Pauli there. Thus the closure contains every
unitary conjugation. The one-wire case already follows from the local
rotations.

An independent pure input can therefore approximate every pure state.
The actual preparations span since a linear subspace in finite dimension
is closed. For readout, the conjugates of a nonconstant vertex projector
span all traceless directions after centering, by simplicity of the
special unitary Lie algebra. Every strict contrast persists under a
sufficiently close finite approximation. This proves both operational
assertions.
\end{proof}

\paragraph{The edge qubit produces a fourth-order loss.}
For the Hamiltonian of Proposition~\ref{prop:edge}, the table loses volume for all sufficiently
small positive times. In fact
\[
                      \ell(t)=-4t^4+O(t^6).
\]
To see this, put $G=Z\otimes Z$ and set
$K_j(t)=\langle j|(I\otimes e^{\mathrm i tX})e^{-\mathrm i tH}|0\rangle$,
taking the matrix elements on the edge. Its final rotation leaves the
partial trace unchanged. In the edge basis the diagonal blocks of $H$
are $Z\otimes X$ and $Z\otimes X+G$, and both off-diagonal blocks are
$I$. Multiplication through second order gives
$K_1(t)=-t^2G/2+O(t^3)$. Since
$K_0^*K_0=I-K_1^*K_1$, polar decomposition gives
$K_0=V_t((1-t^4/8)I+O(t^5))$ with $V_0=I$.
Conjugating the visible output by $V_t^*$ preserves volume and yields
\[
  R\longmapsto R+\tfrac14 t^4(GRG-R)+O(t^5).
\]
Conjugation by $G$ has eight negative and eight positive Pauli
directions. The trace of the fourth-order coefficient is therefore
$-4$. Complex conjugation intertwines the compressed maps at $t$ and
$-t$ because $H$ and the initial edge state are real. Thus $\ell$ is
even near zero.

\paragraph{A field test at strictly negative curvature.}
A variation on this state space illustrates the range of
Corollary~\ref{cor:sharp}. For this illustration allow destructive
measurements of the entire register, so that states are separated
independently of the contact. Keep the same independent preparations
and take
\[
 H_\lambda=Z\otimes X\otimes I+
               \lambda Z\otimes I\otimes X,\qquad \lambda\in\R.
\]
The terms commute and the initial edge has zero $X$ expectation.
The visible first derivative is unchanged. After removing the visible
unitary, tracing out the edge gives
\[
 R\longmapsto \cos^2(\lambda t)R+
     \sin^2(\lambda t)(Z\otimes I)R(Z\otimes I).
\]
Eight Pauli directions acquire the factor $\cos(2\lambda t)$ and the
other eight remain fixed. Hence $-\ell''(0)=32\lambda^2$.
Opposite $X$ settings at the second port and opposite $Z$ settings at
the first give differences $-2\mathrm i[Z,\cdot]$ and
$-2\mathrm i[X,\cdot]$, respectively. Thus $S_\Delta=64$.
At $\lambda=1/4$ the loss is $2$, strictly below $64/6$ for $n=4$.
The local cone is identified even though the pair still has dimension
$64$ and the curvature is strictly negative.

\subsection{Why continuity with spectators matters}\label{sec:boundary}

In the following example reversibility on the isolated pair means a bijection
of its normalized base with the inverse motion available on that base.
The same instructions can act irreversibly on extensions.

\begin{theorem}[An isolated continuous contact with a discontinuous extension]\label{thm:boundary}
If continuity is required only on the isolated pair, the semigroup law
on every extension is consistent with the full returns \eqref{eq:bias},
irreducible returned slopes, the response \eqref{eq:feed} and
preparation spanning at every width, yet $C\ne0$. The isolated motion
is periodic and reversible on the pair, with $B=0$ and a one-dimensional
hidden space. Its product response table agrees at every time with
that of a quantum unitary, so $\ell(t)=0$. On three wires the extension
is discontinuous at zero.
\end{theorem}
\begin{proof}
\emph{States and products.}
Put
\[
 G=(X+Z-I)\otimes(X+Z-I),\qquad g(H)=\Tr(GH),\qquad a=\|G\|_{\rm op}.
\]
Use one Hermitian coordinate $h_M$ on the unmatched wires for each
matching $M$, including $h_\varnothing=\rho$ on the full list. The unit
is $\Tr\rho$. For a pair $e$ let $\Tr_e$ trace out both endpoints
and let $g_e$ contract those two factors against $G$.

Choose any density matrix $\rho$ on the list, a matching $J$ and
Hermitian matrices $R_e$ with $\|R_e-G\|_{\rm op}\le a$ for $e\in J$.
Take the convex hull of the assignments
\[
 h_M=
 \begin{cases}
 \displaystyle\Tr_{\cup M}\!\left[
       \left(\bigotimes_{e\in M}R_e\right)\rho\right],&M\subseteq J,\\
 0,&M\not\subseteq J ,
 \end{cases}
\]
where $\cup M$ denotes the endpoints and identities on unmatched
wires are implicit. The parameter sets are compact, hence so is the
base. Independent products tensor the coordinates of matchings internal
to the two blocks and set every crossing coordinate to zero. On generators
this takes the union of the chosen matchings, proving positivity and
associativity. Permutations relabel all wires, using symmetry of $G$.

\smallskip\noindent\emph{Contact.}
On an ordered pair with underlying edge $e$, use $U_t$ in that order.
At $t=0$ act identically. For $t>0$ set
\[
 h'_M=
 \begin{cases}
 \mathcal U_t h_M,&e\text{ disjoint from }\cup M,\\
 h_M+g_e(\mathcal U_t-I)h_{M\setminus\{e\}},&e\in M,\\
 0,&\text{otherwise}.
 \end{cases}
\]
On generators this conjugates $\rho$, removes all other edges meeting
$e$ and marks $e$ by
\[
 R'_e=G+U_t(R_e-G)U_t^*
\]
with $R_e=0$ if absent. Indeed $U_t^*R'_eU_t=R_e+U_t^*GU_t-G$,
which gives the second line. The bound on the mark is preserved.
This proves positivity and normalization. Repeating the contact adds
times, since the conjugations compose and removal of intersecting
edges is idempotent. Contacts on disjoint pairs commute.

\smallskip\noindent\emph{Readout and conditioning.}
Allow all destructive quantum measurements on a block $S$. An outcome
with matrix $F$ gives output coordinate $\Tr_S(Fh_N)$ for every
matching $N$ on the complement. Also allow a binary measurement on $e$
with output coordinates
\[
 h'_N=\tfrac12\big(\Tr_e h_N\ \pm\ \epsilon h_{N\cup\{e\}}\big),
 \qquad 0<\epsilon\le(2a)^{-1}.
\]
On generators this is ordinary conditioning by $(I\pm\epsilon R_e)/2$,
using zero for an absent mark. These are positive since
$\|R_e\|_{\rm op}\le2a$. Both procedures remove all marks meeting the
measured block. Every branch of positive probability normalizes to
another allowed state, and summing gives discard. On disjoint blocks
these contractions commute with each other and with contacts. The
operations respect independent products, including the zero coordinates
for crossing matchings. Taking products of the signed differences of
the additional tests for $e\in M$ and measuring the remaining qubits
recovers $h_M$ up to the nonzero factor $\epsilon^{|M|}$. Thus the
measurements separate states.

For finite dimensionality of processes, fix the local input and output
ports. In an extended coordinate a matching edge to a spectator can
only be carried along with its local endpoint or have its coordinate
annihilated. No operation confined to the local ports can create a
crossing edge or contract it into an internal coordinate. For each
subset of local endpoints paired to spectators and each injection of
those endpoints into the outputs, record the linear map on the
remaining local matching coordinates. The formulas above act on these
coordinates independently of the spectator partners, leaving spectator
matchings and unpaired spectator qubits untouched. This description
persists by composition and addition and uses only finitely many maps.

\smallskip\noindent\emph{Isolated motion and preparation.}
On the pair the motion is
\[
 (\rho,h)\longmapsto
       \big(\mathcal U_t\rho,\ h+g(\mathcal U_t-I)\rho\big).
\]
In fact, the pair base consists of all density matrices $\rho$
and all $h$ with $|h-g(\rho)|\le a$. The bound follows on generators
and is attained throughout the interval by choosing $R_e=G+sI$,
$|s|\le a$. The blank $(I/4,0)$ is stationary and interior since
$g(I/4)=1<a=(1+\sqrt2)^2$. The motion
has period $\pi$ on the isolated base, with $B=0$ and $C=gA_0$.
The functional $g$ vanishes on $v\otimes\eta$ and $\zeta\otimes v$,
and $A_0$ preserves both subspaces. Thus the visible returns are full
returns. However,
\[
 A_0\big(Y\otimes(I-X)/2\big)=2X\otimes(I-X)/2,\qquad
 gA_0\big(Y\otimes(I-X)/2\big)=-8 .
\]

Independent inputs span the empty-matching coordinate. The nonzero
derivative gives a finite time with nonzero hidden response on that
span. Subtracting the visible part supplies the hidden line alone in
the preparation span. Taking products of these linear combinations
on disjoint pairs and independent inputs elsewhere spans each $h_M$
alone. This proves both the stated coordinate dimensions and preparation
spanning at every width. Finally, every positive-time contact on wires
$2,3$ erases $h_{\{\{1,2\}\}}$. For example take $\rho=I/8$,
$J=\{\{1,2\}\}$ and $R_{\{1,2\}}=G$. The mark coordinate is $I/2$.
The positive-sign test on wires $1,2$ then has probability
$(1+\epsilon)/2$ at zero and $1/2$ for every positive contact time
on wires $2,3$. This proves discontinuity. Since $B=0$, readout separation
would already imply local tomography by Lemma~\ref{lem:complete}.
It therefore fails.
\end{proof}

\subsection{Exact checks on the probability tables}
The code following \verb|\end{document}| in the source uses SymPy
with exact arithmetic. It takes local preparations $I/2,(I+P)/2$
and effects $I,(I+P)/2$ for $P=X,Y,Z$, omitting $Y$ for real matrices.
For $Z\otimes X$ at $(\cos t,\sin t)=(3/5,4/5)$ the table changes
but both determinants are $2^{-24}$. The code checks both returned
slopes and their scalar commutant on $W$. It computes the coefficients
of $\ell$ through degree four directly from the tables by solving
$NQ=N'$ in power series, with $N=C_0^{-1}C_t$ and $\ell'=\Tr Q$.
In the order of the four models in the table, the rank pairs
$(\operatorname{rank}B,\operatorname{rank}C)$ are $(0,16)$ at $c=1/2$,
$(8,0)$, $(8,16)$ and $(0,1)$. The disk preparations at $0,\pi/2,\pi$ span $48$
dimensions, and the edge Hamiltonian with vertex $X,Z$ controls
generates a Lie algebra of dimension $63$ on the three qubits.
As a strict-sign check, the real contact $e^{tXZ\otimes Z}$ gives
$\ell''(0)=-4$, and the two opposite $Z$ settings give
$S_\Delta=32$ as in Corollary~\ref{cor:sharp}.

\section{Conclusion}

The local determinant and the full state space answer different questions.
The sign of $\ell''(0)$ follows from restrictions on the local cone and
from positivity at product outcomes of zero probability. Its saturation
identifies the elementary field and the observable part of the generator.
Even away from equality, the bound \eqref{eq:sharp} separates the
complex cone from every other local possibility when the measured
loss is sufficiently small relative to the change in marginal slopes.
The fixed three-wire extension is what permits the rank-one probes to act
on the correlations left unobserved by those same outcomes.

The dimension threshold concerns transfer \emph{out of} the product span.
A pair with twice the product dimension can still carry readable extra
information. At three times the product dimension, even independently
prepared inputs can begin to populate invisible directions. When
both transfers are nonzero the minimum factor rises to four. Conversely,
stationarity together with a spanning source, or interiority together with
separating readout, eliminates all such directions. The exact implementation
claims involve still another question, the availability of finite control
sequences with the prescribed outcome weights.

\paragraph{Reproducibility.}
The algebraic proofs are independent of the finite examples checked by
computer. To run the checks, extract the lines between \texttt{BEGIN CHECKS}
and \texttt{END CHECKS} after the end of this document in the source.
Remove the initial percent sign and one space on each line and run the
result with Python~3 and SymPy. The code uses exact arithmetic throughout.

\paragraph{AI use disclosure.}
ChatGPT (OpenAI) assisted with mathematical arguments, examples,
literature searches, drafting, verification code and \LaTeX{} preparation.

\begingroup
\small
\raggedright

\endgroup
\end{document}